%% file: beatty.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Ordinary correlations of multiplicative functions on Beatty sequences},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{inputthm}[thm]{Input}
\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bZ}{\widehat{\Z}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cM}{\mathcal M}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathsf H}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}

\newcommand{\av}{\operatorname{av}}

\newcommand{\e}{\mathrm e}
\begin{document}
\begin{center}
{\LARGE\bfseries Ordinary correlations of multiplicative\\[3pt]
functions on Beatty sequences\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
For positive slopes $\alpha_1,\ldots,\alpha_k$ linearly independent
over the rationals, we propose a formula for the ordinary mean of
$\prod_j f_j(\lfloor\alpha_j n+\beta_j\rfloor)$, uniform over
multiplicative functions $f_j$ with values in $[-1,1]$.
A single modulus determined by the slopes accounts for the dependence
between sites. If $1,\alpha_1,\ldots,\alpha_k$ are linearly independent,
the answer is the product of the ordinary means up to the same cutoff,
with an error tending to zero. This gives the Beatty conjecture of
Frantzikinakis as formulated by Ter\"av\"ainen and Walker.
At every fixed Gowers order we also approximate the product
sequence by products of class means, with a modulus allowed
to increase after the cutoff tends to infinity.

We transfer short interval means to Beatty sequences using a common
reconstruction on two ranges of prime progressions. The proof uses
the recovery method of Vojdanovski and the short interval theorems
of Matom\"aki and Radziwi\l\l. It requires no hypothesis on zeros
of $L$-functions. For the separate question of Liouville signs at
arbitrary positive slopes, we use ordinary Chowla for shifts.
We describe the joint law of all finite words, including the zeros
when some rows are read with the M\"obius function.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.2em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{question}
\input{residues}
\input{sampling}
\input{recovery}
\input{windows}
\input{layers}
\input{short}
\input{criterion}
\input{moving}
\input{gowers}
\input{ordered}
\input{signs}
\input{references}

\end{document}

%% file: question.tex
\section{When do the averages factor?}\label{sec:question}

Consider the two integers
\[
           \lfloor\sqrt2\, n\rfloor,\qquad
           \lfloor(\sqrt2+2)n+\beta\rfloor .
\]
If $\beta=0$ they have the same parity. Testing both for oddness
gives $1/2$ in the limit, although the product of the two densities
is $1/4$. This is the example of Ter\"av\"ainen and Walker
\cite[remarks after Conjecture 1.1]{TW}. If $\beta=1/2$, the second
integer gets an extra unit precisely when $\{\sqrt2\, n\}\ge1/2$.
The fractional part is uniform independently of the parity of
the first integer, by equidistribution modulo two. All four pairs
of parities now have frequency $1/4$.

We will show that in this example the parity calculation decides
the question for \emph{all} bounded real multiplicative functions.
Even the tests can be chosen after the cutoff is known.
The proof has two parts. We first show that a single finite
modulus controls the residual arithmetic dependence between the
integer parts. We then prove that no extra correlation comes from
multiplicative functions after taking their means in the relevant
classes.

\subsection{The formula}

Write
\[
 B_j(n)=\lfloor\alpha_j n+\beta_j\rfloor,\qquad
 \alpha_j>0,\quad\beta_j\in\R,\qquad 1\le j\le k .
\]
All slopes, intercepts and the number of sites are fixed. Terms with a
nonpositive argument are omitted. Put $\D=\{z\in\C:|z|\le1\}$,
$\T=\{z\in\C:|z|=1\}$. A multiplicative function has value one at one
and is multiplicative on coprime arguments. We use $\N=\{1,2,\ldots\}$.
Let $\cF_l$, $l\ge2$ an integer, consist of multiplicative functions
$\N\to\D$ whose values at the primes belong to the convex hull
of the $l$-th roots of unity. The values at higher prime powers
can be arbitrary in $\D$. In particular $\cF_2$ contains every
multiplicative function with values in $[-1,1]$.

Suppose for now that $\alpha_1,\ldots,\alpha_k$ are linearly
independent over $\Q$. Let $A$ be the least positive integer
in $\sum_j\Z\alpha_j$, with $A=1$ by convention if that group
contains no positive integer. For $r\in(\Z/A\Z)^k$, let
\begin{equation}\label{eq:pi}
 \pi(r)=\lim_{X\to\infty}\frac1X\#\{n\le X:B(n)\equiv r\bmod A\}.
\end{equation}
The limit exists by rotation on a torus, as detailed in
Section~\ref{sec:residues}. For an individual function $f$ write
\[
 m_X(f;r)=\frac A X\sum_{\substack{1\le m\le X\\m\equiv r\bmod A}}f(m),
 \qquad m_X(f)=\frac1X\sum_{1\le m\le X}f(m).
\]

\begin{thm}[One modulus]\label{thm:main}
Under the independence assumption on the $k$ slopes, for each
fixed $l\ge2$ we have, uniformly for $f_j\in\cF_l$,
\begin{equation}\label{eq:main}
 \frac1X\sum_{n\le X}\prod_{j=1}^k f_j(B_j(n))
 =\sum_{r\in(\Z/A\Z)^k}\pi(r)\prod_{j=1}^k m_X(f_j;r_j)+o(1).
\end{equation}
One may insert a bounded function of $B(n)\bmod A$ on the left
and of $r$ on the right, with a fixed bound.
\end{thm}

For the opening example $A=2$. The second choice of intercept
therefore gives $\prod_j m_X(f_j)+o(1)$. More generally the formula
gives a finite necessary and sufficient condition for this conclusion.
Multiply each residue independently by the $l$-th power of an arbitrary
unit modulo $A$. On each resulting orbit the mass under $\pi$ must
be its cardinality divided by $A^k$. We prove the criterion in
Section~\ref{sec:criterion}, including the necessity of independence
of the slopes and a classification of joint uniformity modulo
every integer.

\begin{cor}[Beatty conjecture]\label{cor:tw}
If $1,\alpha_1,\ldots,\alpha_k$ are linearly independent over $\Q$,
then for real multiplicative $f_j$ with $|f_j|\le1$,
\begin{equation}\label{eq:tw}
 \frac1X\sum_{n\le X}\prod_j f_j(B_j(n))=\prod_j m_X(f_j)+o(1)
\end{equation}
uniformly in the functions. For fixed functions, with
$m(f_j)=\lim_{X\to\infty}m_X(f_j)$, one has
\[
  \frac{\displaystyle\sum_{U<n\le V}n^{-1}\prod_j f_j(B_j(n))}
       {\displaystyle\sum_{U<n\le V}n^{-1}}\ \longrightarrow\
          \prod_j m(f_j)
 \quad(1\le U<V,\ V/U\to\infty).
\]
\end{cor}

Indeed $A=1$, the ordinary means exist by Wirsing's theorem
as recalled in \cite[p.~2]{TW}, and the harmonic assertion
follows by partial summation. In the latter step the two endpoint
means are bounded, and the harmonic average of the errors in prefix
means tends to zero after we discard any fixed initial segment.
In Section~\ref{sec:short} we also verify existence directly
for all fixed functions in $\cF_l$.
The case of arbitrary complex functions would include $n^{it}$
and $n^{-it}$ at two sites. Their product on the two Beatty
sequences tends to $(\alpha_1/\alpha_2)^{it}$, which already rules
out such an extension in general, as in the example after
\cite[Problem 2]{F}. For instance the product of the two ordinary
means has limiting modulus $1/(1+t^2)$ for $t\ne0$.

\subsection{The two kinds of independence}

The logarithmic assertion of Corollary~\ref{cor:tw} with zero
intercepts and a prefix is Conjecture 1.1 of Ter\"av\"ainen and
Walker \cite{TW}, following Frantzikinakis
\cite[Section 1.6, Problem 2 and the ensuing remarks]{F}.
Crn\v cevi\'c, Hern\'andez, Rizk, Sereesuchart and Tao
\cite[Theorem B]{CH} proved logarithmic cancellation for
$\lambda(n)\lambda(\lfloor\alpha n\rfloor)$ with $\alpha$ irrational,
where $\lambda(n)=(-1)^{\Omega(n)}$ and prime factors are counted
with multiplicity. Ter\"av\"ainen and Walker
\cite[Theorems 1.2 and 1.6]{TW} obtained the two-point result
for real multiplicative functions, classified the two-point
Liouville case with general intercepts and proved a strict
saving over the trivial bound in higher order cases.
For one Beatty sequence of irrational slope greater than one
and of finite type, G\"ulo\u glu and Nevans \cite[Theorem 1]{GN}
give a quantitative uniform estimate for a wider family of
multiplicative functions. Their sum is over the image up to
a given value. Here the cutoff is on the common rank and
no bound on the type of an irrational slope is used.
For a different statistic, see the multivariate Erd\H os--Kac
theorem of Yip \cite[Theorem 1.5]{Y}, which requires only pairwise
irrational ratios. All references to problems in \cite{CH,F}
use the preprint versions listed in the bibliography.

For Liouville signs, multiplicative independence of the observations
has a simpler geometric description. A single factor with no
proportional partner can force cancellation.
\begin{thm}[One unpaired site]\label{thm:lambda}
Take arbitrary positive slopes, fixed intercepts and
multiplicative functions $f_{2,X},\ldots,f_{k,X}$ with values in
$\D$. Then
\[
 \frac1X\sum_{\substack{n\le X\\
 B_j(n)/\alpha_j\ne B_1(n)/\alpha_1\ (2\le j\le k)}}
   w(n)\lambda(B_1(n))\prod_{j=2}^k f_{j,X}(B_j(n))=o(1).
\]
Here $w$ is any fixed uniform limit of bounded finite-valued
sequences having $\exp(o(H))$ distinct consecutive words of length
$H$. The error is uniform in the multiplicative functions.
\end{thm}
In particular if every $\alpha_j/\alpha_1$ for $j\ge2$ is
irrational, the restrictions are automatic. This gives ordinary
cancellation in the Liouville problem of
\cite[Conjecture 5.2]{CH}. In Section~\ref{sec:signs} we describe
all joint word frequencies for Liouville and M\"obius with no
independence assumption. An exact collision calls for a common
sign, with a prescribed multiplier. Even for a mixed product
of Liouville and M\"obius readings, a pairing test and finitely
many square divisibility tests decide whether its limiting
mean is zero. For these products this is equivalent to
uniformity in every fixed Gowers norm of order at least two.

A second question in \cite{CH} concerns sequences that commute
with dilations in mean. A bounded sequence $a$ is BMAI
\cite[Definition 2.23]{CH} if for some bounded family of nonzero
complex numbers $\theta_p$, one for each prime,
\begin{equation}\label{eq:bmai}
     \lim_{N\to\infty}\frac1N\sum_{m\le N}
               |a(pm)-\theta_p a(m)|=0 .
\end{equation}
\begin{thm}[Almost invariant sequences]\label{thm:bmai}
Let $1,\alpha_1,\ldots,\alpha_k$ be linearly independent over $\Q$.
If each $a_j$ is BMAI and at least one of them, denoted by $a$, has
\begin{equation}\label{eq:shortzero}
 \lim_{H\to\infty}\limsup_{N\to\infty}
   \frac1N\sum_{m\le N}\left|\frac1H\sum_{0\le h<H}a(m+h)\right|=0,
\end{equation}
then the product $\prod_j a_j(B_j(n))$ has ordinary mean zero.
\end{thm}
This also implies logarithmic cancellation. No hypothesis on
irrational twists of two-point correlations appears here.
Section~\ref{sec:residues} gives a counterexample to
\cite[Conjecture 5.1]{CH} under its stated independence assumption
on two slopes alone. It also explains why joint ergodicity of
range indicators and uniformity of values at the same rank
must be distinguished.

\subsection{Strategy and dependencies}

For one illustration take $B_1(n)=\lfloor\sqrt2\,n\rfloor$,
$B_2(n)=\lfloor\sqrt3\,n\rfloor$. Dilation by a prime $p$ sends the
two arguments to multiples of $p$. With $x=pn$, they are the
multiples of $p$ immediately below $\sqrt2\,x$ and $\sqrt3\,x$.
If we could average out the residues of the two integer parts
modulo $p$, each reading would become a short average of length
$p$. The same operation on the indicator of $p\mid x$ would
restore the full range in $x$. In general the values being read
can themselves reveal the residues.

We use Vojdanovski's method \cite[Part I]{V} to get observations
whose possible words are few enough for this averaging.
Section~\ref{sec:sampling} removes a residual term even when
the two grids are incommensurable. Section~\ref{sec:recovery}
uses the common recovery lemma of \cite[Section 3]{P}.
There are two ranges of primes. Those near $DP$ produce the
intervals on which the observations are averaged. Those near
$P$ let us estimate these averages by applying a short interval
theorem before dilation. Sending $D$ to infinity is what permits
the latter intervals to have lengths tending to infinity.
Sections~\ref{sec:windows} and \ref{sec:layers} prove this
transfer, including the case of a relation with $1$.
Section~\ref{sec:short} uses the results of Matom\"aki and
Radziwi\l\l\ \cite{MR,MRII} to supply the required short means.

In Section~\ref{sec:moving} we allow the slopes to vary with
the cutoff. A change of order $1/X$ can affect the answer.
Section~\ref{sec:gowers} gives the stronger approximation
in every fixed Gowers norm. A fixed modulus suffices for
the ordinary mean at fixed slopes. For the norm we allow
the modulus to increase after taking the limit superior
in the cutoff. A new step there separates the
actions of different primes on the central torus of a joint
nilpotent orbit. Section~\ref{sec:ordered} applies the mean
formula to ordered lists of large prime factors and signs.

Theorems~\ref{thm:main} and \ref{thm:bmai} and the extensions
in Sections~\ref{sec:moving}--\ref{sec:ordered} use the recovery
input of \cite{P} and require no assumption on zeros. For
Theorem~\ref{thm:lambda} we instead take as input the ordinary
normality of Liouville from Vojdanovski \cite[Theorem 1]{V}.
This last input uses the Dirichlet case of the extended Riemann
hypothesis in the analytic part of that work. For this
input see Alp\"oge's announcement with Claude and the compact
formalization in \cite{Alpoge}, or \cite[Corollary 1.2]{OAI}
over the rationals. The two arguments share the sampling lemma.

%% file: residues.tex
\section{What the residues determine}\label{sec:residues}

\subsection{The lifts of a rotation}

Here and in Sections~\ref{sec:recovery}--\ref{sec:short}
we take the slopes to be linearly independent over $\Q$.
Section~\ref{sec:sampling} will not require this assumption. There are two possibilities.
If $1$ is outside their rational span, call this case I. Otherwise,
in case II, there is a unique $\nu\in\Z^k$ with
\begin{equation}\label{eq:relation}
        \nu\cdot\alpha=A,\qquad
        \gcd(A,\nu_1,\ldots,\nu_k)=1.
\end{equation}
Indeed $\{v\in\Z^k:v\cdot\alpha\in\Z\}=\Z\nu$. This gives the
gcd assertion by minimality. Case II includes the possibility
$A=1$.

For an integer $x$ put
\[
 y_j(x)=\lfloor\alpha_j x\rfloor,\qquad
 u_j(x)=\{\alpha_j x\}.
\]
We will use residues of $x$ and $y$ at the same time.
Every limiting frequency in the next lemma refers to ordinary
averaging of $x$. The joint law is unchanged on
$[cX,CX]$ for any fixed $0<c<C$ and is independent of the
limiting time coordinate $x/X$.

\begin{lem}[Two residue laws]\label{lem:lifts}
For each integer $m\ge1$ the following assertions hold.
\begin{enumerate}
\item In case I, $B\bmod m$ is uniform. In case II, if $A\mid m$,
then given $B\bmod A$ the coordinates of $B\bmod m$ are independent,
each uniform over its lifts.
\item Given $u$, the limiting law of $(x,y)\bmod m$ is uniform
in case I. In case II it is uniform on
\begin{equation}\label{eq:relationmod}
 \nu\cdot y\equiv A x-\nu\cdot u\bmod m.
\end{equation}
Here $\nu\cdot u$ is an integer. In both cases these tuples of
residues at coprime moduli are conditionally independent given $u$.
\end{enumerate}
\end{lem}

\begin{proof}
Use Haar measure on the closure of $x\alpha$ in
$(\R/m\Z)^k$, translated by $\beta$ when forming $B$.
This follows by the geometric series test for all characters.
Each irrational coordinate has a continuous uniform marginal.
Each rational coordinate has finite range and its partition into
unit intervals is relatively clopen there. Thus the floor
operations respect convergence. The same calculation on each
fixed interval gives the assertion about time.

For the first assertion the character indices annihilating the
subgroup are those $v$ with $v\cdot\alpha\in m\Z$. In case II,
if $A\mid m$, this lattice is $(m/A)\Z\nu$. Hence the subgroup
is the inverse image of the corresponding subgroup modulo $A$.
This proves the first assertion, including the existence of
\eqref{eq:pi}.

For the second assertion fix $x$ in a residue class $b\bmod m$.
The new annihilator is the set of $v$ with $v\cdot\alpha\in\Z$.
In case II the conditional Haar measure of $y+u$ is therefore
on the entire fibre $\nu\cdot(y+u)\equiv A b\bmod m$.
The joint law of $(x\bmod m,y+u\bmod m)$ is Haar on the compact
subgroup given by this equation with $b$ variable. The marginal
on $b$ is uniform and translation carries each fibre measure to
the next one. Reduction of the second component modulo one has
finite fibres. Their conditional measures are uniform by
translation, proving \eqref{eq:relationmod}. In case I the
annihilator is trivial. The Chinese remainder theorem gives
the independence in either case.
\end{proof}

For periodic tests of fixed periods, Lemma~\ref{lem:lifts} already
gives \eqref{eq:main}, by taking $m$ to be a common multiple
of $A$ and the periods. For general tests we will need the
second assertion. In case II the loss of one independent residue
will be compensated by averaging the position $x$ over a block.

\subsection{A counterexample with unit modulus}

The parity example does not give a unimodular test of zero
mean. Both constraints matter for
\cite[Conjecture 5.1]{CH}. Let $p$ be an odd prime, $\chi$
the quadratic character modulo $p$, and put
\[
    g(m)=\chi(m/p^{v_p(m)}),\qquad
    \alpha_1=\sqrt[3]2,\qquad\alpha_2=\alpha_1+p,\quad
    \beta_1=\beta_2=0.
\]
The two slopes are irrational and linearly independent over $\Q$.
The function $g$ is completely multiplicative, including at $p$
where $g(p)=1$. Take both sequences of that conjecture equal to
$g$. The truncation $g(m)\ind_{p^J\nmid m}$ has period $p^J$
and mean zero by summing the character at each valuation.
Hence the mean of $g$ over any interval of length $H$ has
modulus $O(p^{-J}+p^J/H)$. The inner limit for the absolute
short means exists by periodic approximation. Each
$g(m)g(m+h)$ also has periodic approximants of mean absolute
error $O(p^{-J})$. This gives orthogonality to $e^{2\pi i m t}$
for every irrational $t$, in ordinary and logarithmic averages.
Thus the short mean and twisted correlation assumptions of
the conjecture both hold.

However $(B_1(n),n)$ is jointly uniform at each fixed modulus
by irrational rotation on progressions. Represent its $p$-adic
law by independent Haar integers $U,V$. Then
\begin{equation}\label{eq:counter}
 \lim_{X\to\infty}\frac1X\sum_{n\le X}g(B_1(n))g(B_2(n))
      =\E g(U)g(U+pV)=1-\frac1p.
\end{equation}
The first equality follows by the truncations above. If $U$ is
a unit, the signs agree. Given $p\mid U$, the two Haar integers
$U/p,U/p+V$ are independent and the two signs have mean zero.
The logarithmic mean is the same. Together with
Theorem~\ref{thm:bmai} this locates a necessary change of
hypotheses in the proposed two-slope statement. It leaves
the assertion with $1$ adjoined to the slopes intact.

\subsect{Ranges and ranks}
There is a related distinction for
\cite[Problem 2]{F}. In \cite[Section 1.2]{F} a strictly
increasing integer sequence of positive range density is tested
for total ergodicity via its range indicator. The definition
of joint total ergodicity just before Problem 2 is for bounded
sequences. If applied to the range indicators, that condition
allows \eqref{eq:counter}. Indeed $1,1/\alpha_1,1/\alpha_2$
are rationally independent. Otherwise clearing denominators
would give a nonzero polynomial of degree at most two vanishing
at $\sqrt[3]2$. Both range indicators, up to endpoints, are
interval codings of the rotation with these two reciprocal
frequencies. All their joint word frequencies exist by
equidistribution, also for logarithmic averages. Their joint
system is a factor of a totally ergodic rotation of zero
entropy. The increasing enumerations are independent even
in the stronger sense of \cite[Section 1.3]{F}, since every
nontrivial integer combination has a nonzero linear term.
Yet at equal ranks the values always agree modulo $p$.
This observation concerns only the stated interpretation of
the range condition. The formulation \cite[Conjecture 1.1]{TW}
avoids the issue.

%% file: sampling.tex
\section{Sampling at sites on different grids}\label{sec:sampling}

This section isolates a fact about one sequence that can be used
without any short interval theorem. It will also be used to pass
from the original functions to their predictable parts.

For each large $X$ let $r_X:\N\to\D$. An array has a
\emph{dilation rule} if there are completely multiplicative phases
$\phi_X:\N\to\T$ such that
\begin{equation}\label{eq:dil}
  \frac1X\sum_{m\le C X}|r_X(dm)-\phi_X(d)r_X(m)|=o(1)
\end{equation}
for each fixed positive integer $d$ and each fixed $C>0$.
Write $\cC z=\overline z$. We say that the distinct shift
moments vanish if for every fixed $C>0$, $b\ge1$, distinct
integer shifts $h_1,\ldots,h_b$ and
$\epsilon_1,\ldots,\epsilon_b\in\{0,1\}$,
\begin{equation}\label{eq:mom}
    \frac1X\sum_{m\le C X}
     \prod_{\ell=1}^b\cC^{\epsilon_\ell}r_X(m+h_\ell)=o(1).
\end{equation}
The definitions work along any sequence of cutoffs tending to
infinity.

\begin{prop}[Sampling]\label{prop:sampling}
Let $r_X$ satisfy \eqref{eq:dil} and \eqref{eq:mom}. For
$j=1,\ldots,s$ let
\[
 b_j(m)=\lfloor t_jm\rfloor+u_j(m),\qquad t_j>0,
\]
where $u_j$ are bounded integer sequences with $\exp(o(H))$
distinct words of length $H$. Let $w$ have the same word bound,
with a finite alphabet in $\D$, and vanish if any $b_j(m)\le0$
or $b_j(m)=t_jm$. Let $F_{j,X}:\N\to\D$ have dilation rules
of their own. For $N=\lfloor cX\rfloor$ with $c>0$ fixed,
\begin{equation}\label{eq:sam}
    C_X=\frac1N\sum_{m\le N}w(m)r_X(m)
                           \prod_{j=1}^s F_{j,X}(b_j(m))=o(1).
\end{equation}
One may replace any of the $F_{j,X}$ by arbitrary multiplicative
functions with values in $\D$. The case $s=0$ is allowed.
\end{prop}

The argument uses the divisor sampling of
\cite[Theorem 7 and Lemma 8]{V} and the single estimate from
sampled letters in \cite[Section 2]{E}. We give the proof
because integral slopes, the order of the limits and the
available shift moments are different here. Two features of
bounded perturbations are important. A value has boundedly many
preimages. Also, for an irrational slope, having a common large
prime divisor with the original integer costs a second factor
of the reciprocal prime.

\subsection{A concentrated family of divisors}

For a large parameter $u$ take the set $\cS$ of primes between
$\exp(e^u)$ and $\exp(e^{2u})$, and put
\[
     L=\lfloor e^u\rfloor,\quad Z_0=\prod_{p\in\cS}p,\quad
     R=\sum_{p\in\cS}1/p=u+o(1).
\]
Among products of $L$ distinct primes of $\cS$ choose the
family $\cD$ in a dyadic interval $[Q,2Q)$ of largest
reciprocal mass. Then
\begin{equation}\label{eq:mass}
    \mu=\sum_{d\in\cD}1/d\ge e^{-O(u)}R^L/L!.
\end{equation}
In $L$ independent draws with probabilities $1/(pR)$, the
probability of a repeat is at most $L^2/(R\exp(e^u))$.
There are $O(e^{3u})$ dyadic intervals to consider.
For $0<\xi<1$ put
\[
 W(z)=\sum_{d\in\cD}\ind_{d\mid z},\qquad
 U=\exp((1-\xi)u^2),\qquad V=\exp((1+\xi)u^2).
\]
Draw $d$ with probabilities $1/(d\mu)$ and independently draw
$z$ uniformly modulo $Z_0$. Then
\begin{equation}\label{eq:concentration}
                \Pp(U\le W(dz)\le V)=1-o_{u\to\infty}(1).
\end{equation}
Indeed $dz$ has density $W/\mu$ relative to the uniform law.
Conditionally on $d$, the number $J$ of prime divisors in $\cS$
of $dz$ lies in $L+u+[-u^{3/4},u^{3/4}]$ with probability
$1-o(1)$ by the Chinese remainder theorem and Chebyshev's
inequality. This gives $W(dz)\le\binom J L\le e^{(1+o(1))u^2}$.
For $h=\lfloor u-u^{3/4}\rfloor$ the uniform probability of at
least $L+h$ prime divisors in $\cS$ is at most
$R^{L+h}/(L+h)!$ by a factorial moment. Under the biased law
the probability of that event together with $W<U$ is at most
\[
 \frac U\mu\frac{R^{L+h}}{(L+h)!}\le e^{-\xi u^2+o(u^2)}
\]
by \eqref{eq:mass}. This proves \eqref{eq:concentration}.

\subsection{Which letters can be reused?}

\begin{proof}[Proof of Proposition~\ref{prop:sampling}]
Assume first $s\ge1$. Work with $u$ fixed and suppress the
subscript $X$. For an arbitrary multiplicative neighbour $F_j$
choose, independently at each site and each $p\in\cS$, a unit
phase of expectation $F_j(p)$. Use these phases completely
multiplicatively on the part supported on $\cS$, keeping the
old function on the coprime part. The expected product agrees
with the original one unless some $p^2\mid b_j(m)$, $p\in\cS$.
Positive $b_j(m)$ for $m\le N$ lie in $[1,CN]$ and have
bounded fibres, with $C$ and the fibre bound independent of $u$.
The error in \eqref{eq:sam} is $O(\sum_{p\in\cS}p^{-2})$.
The new functions have exact dilation rules at $d\in\cD$.
We work uniformly over the choices of phases.

Fix an integer $H\ge Q$. Choose $x$ uniformly in the integers
of $[1,3QN]$ and $i$ uniformly in $\{0,\ldots,H-1\}$,
independently. At $v=x+i$, for each $d\in\cD$ dividing $v$
with $m=v/d\le N$ and $w(m)\ne0$, form the labels
\begin{equation}\label{eq:labels}
       \ell_j=d b_j(m)=\lfloor t_j x\rfloor+e_j,\qquad
       |e_j|\le C' H .
\end{equation}
The constant is independent of $u$ because $H\ge Q$.
We count each entry with weight $1/\mu$ inside the expectation
in $x,i$. Impose two more requirements.

\emph{Divisor counts.} Require $W(v)\le V$ and $W(\ell_j)\ge U$
for all $j$. For example, the loss at a neighbour is bounded by
\[
  \frac{1}{3Q N\mu}\sum_{d\in\cD}\ \sum_{m\le N,\ b_j(m)>0}
           \ind_{W(d b_j(m))<U}
  \ll \sum_{d\in\cD}\frac1{d\mu}\frac1N
           \sum_{1\le z\le C N}\ind_{W(dz)<U}.
\]
Here we used bounded fibres and $1/Q\le2/d$.
By periodicity and \eqref{eq:concentration} the limit superior
as $X\to\infty$ tends to zero with $u$. The argument at $v$
uses $z=m$.

\emph{No repeated label at one site.} Discard entries with
$p\mid m$ and $p\mid b_j(m)$ for some $p\in\cS$ and some $j$.
If $t_j=a/b$ is rational, $p$ divides the bounded integer
$b b_j(m)-a m$, which is nonzero on the support. This is
impossible for large $u$. Otherwise write $m=p h$. Then
$\|t_jh\|_{\R/\Z}\le C''/p$. For each fixed $p$,
equidistribution gives upper density at most $2C''/p^2$
in $m$. We can sum at fixed $u$ before letting $u$ tend to
infinity. Since $|\cD|\le2Q\mu$, the discarded weight again
has limit superior $o_{u\to\infty}(1)$.

For fixed $x,i$, distinct retained $d,d'$ cannot now use the
same $\ell_j$. A prime dividing $d'$ but not $d$ would divide
both $v/d$ and $\ell_j/d$. This is the disjointness we will
need. The same letter can be reused at many different $i$.

\subsect{Encoding the offsets}
At each $(j,e)$ with $|e|\le C'H$, round
$F_j(\lfloor t_j x\rfloor+e)$ to a fixed $\eta$-net of the disk
of size $K$, with a convention outside the domain. Toss
independent coins of success probability $\theta$ at all the
positions, independently of $x$. Send, in a prescribed order,
the letters at successes with $W(\lfloor t_j x\rfloor+e)\ge U$.
Call the message $Y$ and the list of coins $B$.

The information $Z$ specifying the retained entries, their weights,
offsets and the positions with $W\ge U$ can be given with
\begin{equation}\label{eq:free}
         \cH(Z)=o_{H\to\infty;u}(H)
\end{equation}
uniformly in $X$. Entropies are in nats. Include just the residues modulo
$Z_0^2$ of $x$ and of all $\lfloor t_jx\rfloor$. These specify all
divisibility tests once the offsets are given, since $pd\mid Z_0^2$
for $p\in\cS$. For each $d$ put $m_0=\lfloor x/d\rfloor$.
The cutoff $m\le N$ takes at most $H+2$ choices. Include words
of length $H+2$ of $w$ and all $u_j$ from $m_0$ onwards, using
a fixed extension to zero. Also include the integers
$d\lfloor t_j m_0\rfloor-\lfloor t_j x\rfloor$, bounded at
fixed $u$, and
\[
   \big(\lfloor t_j(m_0+h)\rfloor-\lfloor t_jm_0\rfloor
          \big)_{0\le h\le H+1}.
\]
The latter words have $O(H)$ possibilities by partitioning the
circle at the breakpoints. These data suffice for
\eqref{eq:labels}. There are only finitely many $d$ at fixed $u$,
proving \eqref{eq:free}. In particular $H$ will go to infinity
\emph{after} taking limits in $X$ and \emph{before} increasing $u$.

By bounded fibres and periodicity,
$\E_x W(\lfloor t_jx\rfloor+e)\ll\mu+o_X(1)$ at fixed $u,H$.
The message thus has
\begin{equation}\label{eq:cost}
      \cH(Y\mid Z,B)\ll H\theta(\mu/U)\log K+o_X(1).
\end{equation}

\subsect{An unbiased estimate}
For each retained entry let $A_{i,d}$ be the product of the
rounded letters at its labels, multiplied by $w(m)$ and the
inverse phases of $d$ at all sites, including the distinguished
site. Thus the factor at a neighbour is the rounded value of
$F_j(\ell_j)$ times $\overline{\phi_{j,X}(d)}$ with the
corresponding dilation phase. Set it equal to zero on discarded entries. With $I_{i,d}$
the event that all $s$ required coins succeed, set
\[
            T_i=\frac1{\mu\theta^s}\sum_{d\in\cD}
                         A_{i,d}\ind_{I_{i,d}} .
\]
It is readable from $Z,B,Y$. Conditional on $x$ its mean is
$\mu^{-1}\sum_d A_{i,d}$. Distinct retained entries at a given
$i$ use disjoint lists of coins. The diagonal and the other
pairs therefore give
\begin{equation}\label{eq:second}
 \E|T_i|^2\le\mu^{-2}\E W(v)(\theta^{-s}+V)
           =(\theta^{-s}+V)/\mu+o_X(1).
\end{equation}
Writing $v=dm$ gives
\begin{equation}\label{eq:extract}
 \E\, r(x+i)T_i=\frac{|\cD|}{3Q\mu}C_X
       +O_s(\eta)+o_{u\to\infty}(1)+o_{X;u,H,\eta}(1).
\end{equation}
For each $d$ all but $O_H(1)$ of the $m\le N$ correspond to
an allowed $x$ before the additional tests. Inverting the phases
costs $o_X(1)$ by \eqref{eq:dil} and bounded fibres. The coin
probabilities have already cancelled when estimating the rounding
error. The coefficient of $C_X$ lies between $1/3$ and $2/3$.

Put $m_i=\E[r(x+i)\mid Z,B,Y]$ for each fixed $i$.
Given $x$, generate independent signs with means
$\Re r(x+i)$, using randomness independent of the coins.
By \eqref{eq:mom} their joint law tends to the uniform law on
the $H$-cube. Indeed each nonempty product expands in choices
of conjugations. Their conditional means given $Z,B,Y$ are
$\Re m_i$. The deficit of the entropy of a sign of mean $b$
from $\log 2$ is at least $b^2/2$. By subadditivity, the
chain rule and independence of the coins from the word,
\[
    \tfrac12\sum_{i<H}\E(\Re m_i)^2
   \le H\log 2-\cH(\text{sign word})+\cH(Z)+\cH(Y\mid Z,B).
\]
Apply the same argument to imaginary parts. Together with
\eqref{eq:free}--\eqref{eq:second}, Cauchy--Schwarz for
$\E m_i T_i$ bounds the squared modulus of the left side
of \eqref{eq:extract}, in the successive upper limits
$X\to\infty$ and $H\to\infty$, by
\[
                    O\big(\theta(\theta^{-s}+V)U^{-1}\log K\big).
\]
Choose $\theta=U^{-1/(2s)}$ and $0<\xi<1/(8s+1)$. This tends
to zero as $u\to\infty$. Letting $\eta\downarrow0$ proves
\eqref{eq:sam}. For $s=0$ take $x$ uniform up to $N$ and give
only the $H$-word of $w$ as $Z$. The same entropy bound and
Cauchy--Schwarz give the conclusion by averaging over $i$,
with endpoint error $O(H/N)$.
\end{proof}

\subsection{Moving the distinguished site to the integers}
\label{sec:inverse}

Under the assumptions of Theorem~\ref{thm:lambda}, replace
$\lambda$ by any $r_X$ satisfying \eqref{eq:dil} and
\eqref{eq:mom}, and allow the neighbours in
Proposition~\ref{prop:sampling}. We claim that the same
conclusion holds. By uniform approximation we can take a
finite-valued weight, scaled to have modulus at most one.

Set $m=B_1(n)$ and write $n=\lfloor m/\alpha_1\rfloor+q$.
Only finitely many integers $q$ are possible. On each branch
impose $B_1(n)=m$ by an indicator. The range of $m$ can be
replaced by $[1,\lfloor\alpha_1 X\rfloor]$ at cost $O(1)$ terms.
For $t_j=\alpha_j/\alpha_1$ the perturbed sites are
\[
   \lfloor t_jm\rfloor+
      \left\lfloor\{t_jm\}-\alpha_j\{m/\alpha_1\}
                           +\alpha_j q+\beta_j\right\rfloor .
\]
The indicated return test and these bounded perturbations are
codings of a rotation by a fixed polyhedral partition. So are
the extra exclusions at rational $t_j$, using the denominator
as a further rotation coordinate if needed. For a word of
length $H$ there are $O(H)$ translated cutting planes in a
cube of fixed dimension, including the cuts needed for
fractional parts. They give polynomially many cells, counting
all faces. Pulling back $w$ uses a word of $w$ of length $O(H)$
and one of $O(H)$ possible lists of increments of
$\lfloor m/\alpha_1\rfloor$. Finite endpoint corrections do
not affect the subexponential bound. Thus
Proposition~\ref{prop:sampling} proves the claim.

\begin{proof}[Proof of Theorem~\ref{thm:lambda}]
Use complete multiplicativity of $\lambda$ and
\cite[Theorem 1]{V} for \eqref{eq:mom} and apply the claim.
\end{proof}

%% file: recovery.tex
\section{From the original letters to a common observation}
\label{sec:recovery}

We now formulate the transfer result. One should be able to use
short means taken on a much simpler set of arguments than the
Beatty sequences. The hypotheses below only test consecutive
integers in each fixed residue class.

Take fixed periodic weights $w_j$ of common period $M$, with
values in $\D$, and arrays $f_{j,X}:\N\to\D$ satisfying
\eqref{eq:dil}. Set $F_{j,X}=w_j f_{j,X}$ and let $c_j$ be
functions on $\Z/A\Z$ of modulus at most one.
For one row, suppress the index $j$ and define
\begin{equation}\label{eq:err}
 E_H(F,c)=\max_{r\bmod A}\ \sup_{T>0}\ \limsup_{X\to\infty}
 \frac1{TX}\sum_{TX<m\le2TX}
 \left|\frac1H\sum_{h=0}^{H-1}
  \ind_{m+h\equiv r\bmod A} F_X(m+h)-\frac{c(r)}A\right|^2 .
\end{equation}
In particular $T$ is fixed before we take the upper limit. This
is convenient because two different ranges of primes will change
the scale by different fixed factors.

\begin{thm}[Short means suffice]\label{thm:transfer}
Suppose that $\alpha_1,\ldots,\alpha_k$ are linearly independent
over $\Q$. If $E_H(F_j,c_j)\to0$ as $H\to\infty$ for all $j$,
then
\begin{equation}\label{eq:transfer}
 \frac1X\sum_{X<n\le2X}\left(\prod_j F_{j,X}(B_j(n))
                 -\prod_j c_j(B_j(n)\bmod A)\right)=o(1).
\end{equation}
If only one row, say the first, is tested, then
\begin{equation}\label{eq:onebound}
 \limsup_{X\to\infty}
 \left|\frac1X\sum_{X<n\le2X}\prod_j F_{j,X}(B_j(n))\right|
 \ll_{\alpha,\beta,k}\liminf_{H\to\infty}\sqrt{E_H(F_1,0)} .
\end{equation}
In particular the constant in \eqref{eq:onebound} is independent
of $M$. Both conclusions apply on any sequence of scales.
\end{thm}

We give the proof over the next three sections. The reason for
keeping a quantitative comparison in \eqref{eq:onebound} is
that periodic approximation may only make the right side small.

\subsection{A limit law along the positive time axis}

Pass to a subsequence realizing any proposed failure of the
theorem, and take pointwise limits of the phases in
\eqref{eq:dil}, denoted by $\phi_j$. The same rule holds
with these limiting phases. For positive reduced rationals set
\[
     f_{j,X}(b/d)=\overline{\phi_j(d)} f_{j,X}(b),
\]
and give each function the value zero at nonpositive rationals.
On the locally compact space
$(0,\infty)\times\bZ\times(\D^k)^\Q$ take a further vague limit
\begin{equation}\label{eq:law}
  \cM=\lim_X\sum_{m\ge1}\frac1m\,
  \delta_{(m/X,m,(f_{j,X}(m+i))_{j,i})}.
\end{equation}
Here $\bZ$ is the ring of profinite integers. Write a point
of this space as $y=(t,z,(X_{j,i}))$, with $X_i$ the entire
vector at $i$. This space is metrizable, and local bounds on
the time marginal give subsequential compactness. The base
measure is $(\dd t/t)\dd z$, with Haar probability for $z$.
The transformations
\[
 Sy=(t,z+1,(X_{j,i+1})),\qquad
 D_d y=(dt,dz,(\phi_j(d)X_{j,i/d}))
\]
use multiplication by the integer $d$ in the two base coordinates
of $D_d$. For $K_d(z)=d\ind_{d\mid z}$ we have
\begin{equation}\label{eq:laws}
 S_*\cM=\cM,\qquad (D_d)_*\cM=K_d\cM,\qquad
 D_d S=S^dD_d,\qquad D_dD_e=D_{de}.
\end{equation}
The map $D_d$ is an isomorphism onto its slice.
For the measure identities, shift the summation index or
substitute $m'=dm$ in \eqref{eq:law}. The possible errors
from a dilation of a letter vanish by \eqref{eq:dil}.
Indeed at a fixed rational shift the reduced denominator is
fixed. Cancelling its gcd with $d$ leaves an integer dilation
on a fixed progression of numerators. Restriction to this
progression costs a fixed factor in the mean absolute error.
Continuous cylinder tests and approximation justify the identities.
Thus the use of a dilation rule in mean produces exactly the
law used in \cite[Section 3]{P}.

Let
\[
   M_{j,i}=\E_{\cM}[X_{j,i}\mid t,z,(X_b)_{b\ne i}],\qquad
   M_j=M_{j,0}.
\]
We may normalize on compact time intervals since time is in
the conditioning. The conditional mean at $i$ leaves out every
component at $i$. It satisfies
\begin{equation}\label{eq:equiv}
   M_{j,i}\circ S^v=M_{j,i+v},\qquad
   M_{j,di}\circ D_d=\phi_j(d) M_{j,i}.
\end{equation}
These follow by the bijections on exterior indices and by
\eqref{eq:laws}, since the slice belongs to the base.

\subsection{The recovery input}

Here is the input from \cite[Lemmas 3.1 and 3.2]{P}, based
on \cite[Proposition 4 and Sections 3--7]{V}. A dictionary of
length $P$ for an observation $C$ is a deterministic finite
set containing $(C(S^v y))_{0\le v<P}$ for almost every $y$.
The following statements hold for the above law, with no
assumption on the distribution of the original functions beyond
the dilation structure.

\begin{inputthm}[Exterior means and common recovery]\label{inp:rec}
\leavevmode
\begin{enumerate}
\item Each $M_{j,i}$ is measurable from the base and the
letters outside any prescribed finite set of rational indices.
\item For any fixed integer $D'\ge2$ there are arbitrarily large
integers $P$ and measurable $C_j$ taking values in $\D$ such that,
along this sequence,
\begin{equation}\label{eq:recover}
 \E_{P\le p<2D'P,\ p\ {\rm prime}}\ \sum_j
    \int_{1/D'\le t\le5}
       |C_j(D_p y)-\phi_j(p)M_j(y)|^2\,\dd\cM(y)=o_{D'}(1).
\end{equation}
For each $j$ there is a dictionary of length $P$ for $C_j$
whose log cardinality is $o_{D'}(P/\log P)$.
\end{enumerate}
\end{inputthm}

To clarify the use of this recent input, the assertions in
\cite[Section 3]{P} concern the law itself. The nonzero integral used there to select a
time unit plays no role in the two lemmas, as is also clear
by rescaling time in \eqref{eq:laws}. In the first,
two divisors of the same upper residue are exchanged, so that
a finite list of queried letters can avoid any second prescribed
list. In the second, the predictor for one component can read
all components at other indices. The common scale is selected
by adding their reconstruction errors before choosing the final
prime range. These arguments use the base and transformation
identities \eqref{eq:laws}, bounded letters and
\eqref{eq:equiv}. The passage from exact dilations of arithmetic
functions to \eqref{eq:dil} was made before invoking this input.
No simultaneous inverse theorem for multiplicative functions
is used here.

\subsection{Realizing the observations}

We record how to interpret a reading of a measurable observation
at an integer such as $B_j(n)$ or $p B_j(n)$. This also fixes
the order of all subsequent limit operations.

For the countable collection of observations needed below,
including $M_j$ and the $C_j$ for each selected $P$, choose
bounded continuous approximations on the space of \eqref{eq:law}
converging in local $L^2(\cM)$. A diagonal choice with the
approximation index increasing sufficiently slowly gives
arrays of values on the integers by evaluation on the atoms
in \eqref{eq:law}. For every finite list their joint limiting
law, together with the original coordinates, is the law of
the prescribed observations. This includes readings at
$dm+b$, $d\ge1$, $b\in\Z$ fixed, which on the limiting space
are compositions with $S^b D_d$. Indeed for continuous
approximants the assertion follows from the same cylinder
calculation as \eqref{eq:laws}. The error in the limiting
square integral is bounded by a fixed multiple of the local
$L^2$ error squared by \eqref{eq:laws}. Diagonalize over a
countable dense family of compactly supported tests, the
integer shifts and dilations, and the approximants. Weights
and endpoints in time with null discontinuity sets follow by
approximation.

When the origin is $\lfloor\gamma x\rfloor$ with fixed
$\gamma>0$, we can take further joint limits with the rotation
variables and all needed residue data, using compactness.
The marginal of any one row of observations, including its
integer shifts, is dominated on each fixed time window by a
constant times its single-integer law. This follows from
bounded fibres, then passage to the limit for continuous
nonnegative tests. In particular the dictionary support is
preserved. We do not claim independence of the observations
from the rotations or residues. We will charge the cost of
selecting the words after seeing all of these data.

\subsection{Projection before the change of scale}

Write $M_{j,X}(m)$ for the realizations just constructed.
In \eqref{eq:transfer} or \eqref{eq:onebound} one may replace
each $f_{j,X}$ by $M_{j,X}$ with an $o(1)$ change. Indeed both
obey \eqref{eq:dil} by \eqref{eq:equiv}. The half difference
satisfies \eqref{eq:mom}. In the limiting law condition at
one of the distinct indices in the product. By
Input~\ref{inp:rec}(1), all other factors are measurable
in the conditioning field, while the chosen difference has
conditional mean zero. This works on every compact time
window, and a short prefix can be discarded.
Apply Section~\ref{sec:inverse} to each term of the telescoping
difference. All relative slopes are irrational. The product of
the $w_j(B_j(n))$ has polynomial word complexity by the rotation
argument there. A difference of prefixes gives the dyadic assertion.

We also need a second property of the projection. For any finite
list of shifts $h$, any bounded coefficients $b_h$ and target
$g$, all measurable from the base, and any compact time interval $I$,
\begin{equation}\label{eq:orth}
 \int_{t\in I}\left|\sum_h b_h M_{j,h}-g\right|^2\,\dd\cM
 \ \le\
 \int_{t\in I}\left|\sum_h b_h X_{j,h}-g\right|^2\,\dd\cM .
\end{equation}
In fact, every $X_{j,h}-M_{j,h}$ is orthogonal to the predicted
sum and the target by the same measurability. Thus the
short mean estimate passes to the predicted letters. Also
$\E[M_j\mid t,z]=\E[X_{j,0}\mid t,z]$.

%% file: windows.tex
\section{Two ranges of primes}\label{sec:windows}

A reading at the upper scale will be averaged over an interval
of length about $DP$. We have no short interval theorem for
the observation $C_j$. We will instead estimate averages over
progressions with step about $P$, for which \eqref{eq:recover}
lets us return to the original short means. The crucial point
is to compare the phases at the two prime steps.

\subsection{Resampling residues}

The same elementary concentration estimate will be used twice.
Suppose $L$ random variables $R_1,\ldots,R_L$ are conditionally
independent given $\mathcal A$. For each possible record $w$ in
a deterministic list $\mathcal W$, let $V_i(w)$ be a complex
function of $R_i$ and $\mathcal A$, of modulus at most $B$
and of conditional mean zero. Then
\begin{equation}\label{eq:hoeff}
 \E\max_{w\in\mathcal W}
    \left|L^{-1}\sum_{i=1}^L V_i(w)\right|
      \ll B\sqrt{\log(2|\mathcal W|)/L}.
\end{equation}
Indeed the exponential moment of each real or imaginary part
at a real argument $t$ is at most $\exp(t^2B^2/2)$ by convexity
and the bound $\cosh u\le e^{u^2/2}$. Multiply the conditional
bounds, sum over the list and the four signed parts and optimize
in $t$. In particular the record actually used can depend on
all the $R_i$. To bound an average of absolute values of
\emph{integrals}, we may insert a deterministic phase for each
$i$ that makes its integral real and nonnegative, before applying
\eqref{eq:hoeff}.

Take $D\ge3$ an integer, fixed until after the limit in $P$.
Use the primes in the two intervals
\[
             \cP=[DP,2DP),\qquad \cQ=[P,2P).
\]
In subscripts such as $\E_{p\in\cP}$ these denote sets of primes
with counting probability. Put $L_0=AM$. We can restrict
either set to one invertible class $b\bmod L_0$, denoting
these sets by $\cP_b,\cQ_b$.
Take constants $0<c_*<C_*$ so that, for all $DPX\le x\le4DPX$, the numbers $\lfloor\alpha_j x\rfloor/X$
lie strictly inside the window
\[
                 I=[c_*DP,C_*DP]
\]
for all large $X$, with slack for shifts of size $O_{\alpha,\beta}(DP)$
in the integer argument. Write $\mu_I$ for $\cM$ restricted to this
window and normalized to mass one.

Choose the observations of Input~\ref{inp:rec}(2) so that
\begin{equation}\label{eq:bands}
 \E_{\ell\in\cB}
 \int_{c_0\le t\le C_0D}
     |C_j(D_\ell y)-\phi_j(\ell)M_j(y)|^2\,\dd\cM(y)=o(1)
\end{equation}
for $\cB=\cP,\cQ$ and for each of the restricted sets. Here
$[c_0,C_0 D]$ contains all the $I/\ell$ and all the lower windows
$[\alpha_j,2\alpha_j]$ in its interior. To do this, replace the
time variable by $t/(C_0D)$ and take $D'$ in the input larger
than $D$ and $C_0D/c_0$. The identities are unchanged under
this rescaling, and each list has a positive limiting proportion
in the full band by the prime number theorem for fixed progressions.
All little-oh errors in this section are along the common sequence
$P\to\infty$ at fixed $D$, fixed short length $H$ and fixed periods.

\begin{lem}[Inserting one progression]\label{lem:insert}
Let $U_\ell(y)$ be bounded by a fixed constant, formed from $z\bmod L_0$
and the $C_j(S^v y)$ with $|v|\le C P$ for fixed $C$. Its rule
may depend on $\ell$. For either prime range, also with a fixed
invertible residue restriction, we have
\[
  \E_{\ell\in\cB}\left|\int(K_\ell(z)-1)U_\ell(y)\,\dd\mu_I(y)\right|=o(1).
\]
\end{lem}
\begin{proof}
Insert the deterministic phases described after \eqref{eq:hoeff}.
By stationarity average first over translations $S^v$,
$0\le v<P$. The required words have length $O_C(P)$, hence
lie in a list with log cardinality $o(P/\log P)$ by concatenating
a fixed number of dictionary words. At fixed $z\bmod L_0$ and
for a prescribed word, the $\ell$-th summand after averaging over
$v$ depends only on $z\bmod \ell$. It is centered and independent
between primes by Haar measure, and its modulus is $O_D(1)$
since $\ell\ge P$ and $\ell/P\le2D$. Formula~\eqref{eq:hoeff}
gives the claim. It applies also when the observed word is
selected using the prime residues.
\end{proof}

\subsection{Calibration and the smaller steps}

Suppress the index $j$ again. For $r\bmod A$ and $b$ an
invertible class modulo $L_0$ write
\[
     G_{b,r}(y)=\ind_{z\equiv br\bmod A}w(b^{-1}z)C(y),
     \qquad \gamma_r=c(r)/A.
\]
The inverse inside the weight is taken modulo $M$.
We will use either $E_H(F,c)\to0$, or $c=0$ with no further
condition. In the former case the base mean satisfies
\begin{equation}\label{eq:basemean}
  \int \ind_{z\equiv r\bmod A} w(z) M_j(y)\,\dd\mu_J(y)
         =\gamma_r
\end{equation}
on every compact interval $J$ of positive length in $(0,\infty)$.
In fact the expectation is unchanged on replacing $M_j$ by
$X_{j,0}$ and then averaging its translates with the
translated coefficients. Bound the discrepancy by
\eqref{eq:err}, covering $J$ by finitely many dyadic intervals,
and send $H\to\infty$.

For $\ell$ in either restricted set, insert $K_\ell$ in the mean of
$G_{b,r}$ by Lemma~\ref{lem:insert}. Use \eqref{eq:laws}
to pull the integral down to $I/\ell$ and then \eqref{eq:bands}.
The unit $\ell$ cancels $b^{-1}$ in the weight, and the congruence
becomes $z\equiv r\bmod A$. It follows from \eqref{eq:basemean}
that
\[
   \E_{\ell\in\cB_b}\left|\int G_{b,r}\,\dd\mu_I-\phi_j(\ell)\gamma_r\right|
     =o(1),\qquad \cB=\cP,\cQ.
\]
The same observation and time window occur on both lists.
In particular
\begin{equation}\label{eq:cal}
  \E_{p\in\cP_b,\ q\in\cQ_b}|(\phi_j(p)-\phi_j(q))\gamma_r|=o(1).
\end{equation}
If $c=0$ this last identity is automatic, including the case
where \eqref{eq:basemean} was not assumed.

For $q$ in the smaller range, apply Lemma~\ref{lem:insert} to
the squared error of the average on the progression of step $q$
and length $H$. This reads a word of length at most $2HP+1$.
We obtain
\begin{align}
 &\E_{q\in\cQ_b}\int\left|
   \frac1H\sum_{h<H}G_{b,r}(S^{qh}y)-\phi_j(q)\gamma_r
                       \right|^2\,\dd\mu_I(y)\notag\\
 &=\E_{q\in\cQ_b}\int\left|
    \frac1H\sum_{h<H}\ind_{z+h\equiv r\bmod A}w(z+h)M_{j,h}
                   -\gamma_r\right|^2\,\dd\mu_{I/q}(y)+o(1)
         \label{eq:prog}\\
 &\ll_{c_*,C_*} E_H(F,c)+o(1).\notag
\end{align}
Here and below $h<H$ in an average over $H$ shifts means
$0\le h<H$. For the equality, pull down by $D_q$, use
$S^{qh}D_q=D_q S^h$, and apply \eqref{eq:bands} at the
$H$ translates. For the bound, use \eqref{eq:orth} and then
\eqref{eq:err}, since the ratio of endpoints of $I/q$ is
$C_*/c_*$. The constant is independent of $D$ and $L_0$.
Each $P$ and hence every endpoint here is fixed when forming
the arithmetic limit \eqref{eq:law}.

\subsection{Ordinary intervals at the upper scale}

For a finite integer interval $J$ let $\av_{s\in J}$ denote
the average with counting probability. For $p\in\cP_b$ put
\begin{align}
    V_p(y)&=\overline{\phi_j(p)}\, w(b^{-1}z) C(y),&
    V_p^0(y)&=c(b^{-1}z\bmod A).
\end{align}
The functions $V_p$ depend on the row, which we have suppressed.

\begin{lem}[Replacing a block mean]\label{lem:block}
For each $p$ let $J_p$ be an integer interval of length at least
$\eta DP$ with $0<\eta<1$ fixed. For any class $r'\bmod A$,
\begin{align}
 \E_{p\in\cP}\int
 \left|\av_{s\in J_p}\ind_{z+s\equiv r'\bmod A}
               (V_p-V_p^0)(S^s y)\right|\,\dd\mu_I(y)
 \ll_{\alpha,\beta,k}
    \sqrt{E_H(F,c)}+\frac H{\eta D}+o(1). \label{eq:blocks}
\end{align}
The constant is independent of $M$.
\end{lem}
\begin{proof}
Restrict to $\cP_b$, take $r=b^{-1}r'$ and average over
$q\in\cQ_b$. A block of length $Hq$ is the union of the
$H$-term progressions starting at its first $q$ places.
By stationarity, Cauchy--Schwarz and \eqref{eq:prog}, the
expected absolute discrepancy of its average of $G_{b,r}$
from $\phi_j(q)\gamma_r$ is $O(\sqrt{E_H(F,c)})+o(1)$.
For each $q$ the bound before averaging is unchanged by any
deterministic translation. Tile $J_p$ with such blocks, paying
$O(H/(\eta D))$ for the remainder. Equation~\eqref{eq:cal}
allows the change from $q$ to $p$ in the target phase.
The mean of $V_p^0$ with the residue indicator differs from
$\gamma_r$ by $O(1/|J_p|)$. Multiply the first mean by the
inverse phase and combine the estimates. Finally average the
bounds over $b$ with their actual proportions.
\end{proof}

This is where a common observation on both prime ranges is
essential. With unrelated observations the calibration
\eqref{eq:cal} would have no common integral to compare, and
the progression estimate would control a different word.

%% file: layers.tex
\section{Averaging the lifted integer parts}\label{sec:layers}

We finish the proof of Theorem~\ref{thm:transfer}. The integer
part in a dilated row tells us which letter of its upper word to
read. The choice initially depends on the residue of the upper
origin. We will average out that dependence while keeping the
entire word available.

Write $N=DP$. For $p\in\cP$ and $x=pn$, the argument
$pB_j(n)$ is the unique multiple of $p$ in
\[
        (\alpha_j x+p(\beta_j-1),\ \alpha_j x+p\beta_j].
\]
The observation $V_{j,p}$ of Section~\ref{sec:windows} at this
argument recovers $w_j(B_j(n))M_{j,X}(B_j(n))$ with mean error
$o(1)$ over $p,n$ in the successive limits $X\to\infty$ and
$P\to\infty$. Indeed apply \eqref{eq:bands} with the change
of variable $m=B_j(n)$, using the bounded fibres and the fixed
compact range of $m/X$ bounded away from zero. The weight is exact
since $w_j(b^{-1}pB_j(n))=w_j(B_j(n))$ for $b\equiv p\bmod M$. We interpret the observations by
their realizations on integers as in Section~\ref{sec:recovery}.
The target $V^0_{j,p}$ at the same position is exactly
$c_j(B_j(n)\bmod A)$ for the periodic realization.

\subsection{The residue calculation}

After projection, average the recovered product over $p\in\cP$.
At each $p$ write the sum over $n$ as a sum over $pX<x\le2pX$
with weight $K_p(x)$ and normalization $1/(pX)$. Shift the
summation variable by $v$ and average over $0\le v<N$.
The endpoint change vanishes for fixed $D,P$. With $y=y(x)$,
$u=u(x)$ as in Lemma~\ref{lem:lifts}, write the position as
$y_j+s_j$. For $p\mid x+v$ the rule is
\begin{equation}\label{eq:rule}
 \begin{split}
   s_j&\equiv-y_j\bmod p,\\
   \alpha_j v+u_j+p(\beta_j-1)&< s_j\le
                         \alpha_j v+u_j+p\beta_j .
 \end{split}
\end{equation}
In particular $|s_j|\le C N$ for fixed $C$. Denote the upper
word read at row $j$ by
\[
       T_{j,p}(s)=V_{j,p}\text{ at the integer }y_j+s .
\]
This notation stands for its limiting joint law. It is consistent
for all the $s$ used, since the marginal is the law of a word
under translations, possibly with a bounded density.
All these words for the different $p$ are determined by the
$C_j$ words, $y\bmod L_0$ and the fixed rules for $V_{j,p}$.
The same holds with any subset replaced by the periodic targets.
Neither the divisibility weight $K_p$ nor the choice of the
offsets is part of this record.

In the limit at fixed $P,D$, the shifted average at this origin
has the form
\begin{equation}\label{eq:select}
 \E_{p\in\cP}\frac{N}{p}\ind_{p/N<t\le2p/N}
   \frac1N\sum_{v<N}K_p(x+v)\prod_j T_{j,p}(s_j),
                  \qquad t=x/(NX).
\end{equation}
It is integrated against the limiting law with time marginal
$\dd t$ on $[1,4]$ coming from $(NX)^{-1}\sum_x$.
In \eqref{eq:select}, outside the support of $K_p$ the product
may be assigned any bounded value.

We claim that, at cost $o(1)$ after integration and $P\to\infty$,
we may replace the rule involving $(x,y)\bmod p$ at each $p$
by its conditional average given $u$. In doing so the words
themselves remain fixed. To see this, condition on $u,t$ and
$(x,y)\bmod L_0$. By Lemma~\ref{lem:lifts} the packets of
residues at the different large primes are independent and
have the stated laws. For prescribed words, subtract the
conditional average in \eqref{eq:select}. Each summand indexed
by $p$ is centered and bounded, because among the $N$ choices
of $v$ at most one gives $p\mid x+v$ and $p/N\le2$.
There are $O_D(1)$ dictionary words of length $P$ needed to
specify a word of length $2CN+1$ in a row. The total list of
records has log cardinality $o_D(P/\log P)$. Apply
\eqref{eq:hoeff}, then use the actual words, which may depend
on every residue packet. Any discontinuities at the cuts in
\eqref{eq:rule} cause no problem in forming the initial limit.
For irrational coordinates they have zero probability, and for
rational coordinates the allowable $u_j$ are a finite set.
This proves the claim.

\subsection{The two shapes of the average}

In case I, $K_p$ has conditional mean one and, at each $v$,
the $s_j$ are independently uniform over the $p$ integers in
their respective intervals in \eqref{eq:rule}. In case II,
$x\bmod p$ is still uniform, since for large $p$ some component
of $\nu$ is a unit modulo $p$. Conditional on $x+v=0\bmod p$,
the $s_j$ are uniform on the part of the box in
\eqref{eq:rule} cut out by
\begin{equation}\label{eq:plane}
            \nu\cdot s\equiv A v+\nu\cdot u\bmod p .
\end{equation}
There are $p^{k-1}$ choices. Thus in case II the inner
conditional average, including $v$, is
\begin{equation}\label{eq:layer}
   \frac1{N p^{k-1}}\sum_{0\le v<N}
    \ \sum_{\substack{s\text{ in the intervals of }\eqref{eq:rule}\\
                 \nu\cdot s\equiv A v+\nu\cdot u\bmod p}}
                          \prod_j T_{j,p}(s_j).
\end{equation}
The individual residue conditions of \eqref{eq:rule} no longer
appear.

It would in general be wrong to replace the inner sum for a fixed
$v$ by a product of interval means. Instead, write
\begin{equation}\label{eq:eliminate}
             v=(\nu\cdot s-\nu\cdot u-p\ell)/A .
\end{equation}
Only boundedly many integers $\ell$ occur because $p\ge N$ and
$s=O(N)$. For each $\ell$, integrality of $v$ is now a condition
modulo the \emph{fixed} integer $A$. The remaining inequalities,
including $0\le v<N$, describe a polytope in $s$ of diameter
$O(N)$ cut out by boundedly many planes with fixed normals.
If a normal is zero, its inequality is tested as a constant
before forming the polytope. This takes care also of exact faces
for a rational slope. For instance, in the opening example
$\nu=(-1,1)$, $A=2$. The equation
$s_2-s_1=2v+\nu\cdot u+p\ell$ leaves only a parity test after
$v$ is eliminated.

\subsection{Using the short means}

Fix $0<\eta<1$. Tile a fixed box containing $[-CN,CN]^k$ by
half-open cubes of integer side $\lceil\eta N\rceil$, enlarging
the containing box by at most that much on each side.
In case II the cubes meeting a bounding plane have total
normalized mass $O(\eta+1/N)$ in \eqref{eq:layer}, uniformly in
$p$ and $u$. Indeed each lies in a strip of width $O(\eta N+1)$
about a fixed-direction plane. Counting along one coordinate with
nonzero normal component gives $O((\eta N+1)N^{k-1})$ integer
points. There are boundedly many planes and values of $\ell$, and
$Np^{k-1}\ge N^k$. This bound also covers lower-dimensional
polytopes.

On each remaining inside cube split $s$ into classes modulo $A$
in every component to enforce \eqref{eq:eliminate}.
Each contribution is now a product of block means with residue
indicators, times the volume in lattice points divided by
$Np^{k-1}$. In case I use the same grid for the box at each
$v$, with denominator $p^k$, then average over $v$. The error
from the faces is again $O(\eta+1/N)$. Thus in both cases the
required one-dimensional intervals come from a fixed grid.
The choice of inside cubes may still depend on the observed
rotations and residues.

Use Lemma~\ref{lem:block} to replace $T_{j,p}$ by the word of
$V_{j,p}^0$ in each row. The residue of $s_j$ can be converted
to that of $y_j+s_j$ by summing the absolute errors over the
$A$ possible translated classes. For a fixed cube, the error
in the product is bounded by the sum of the individual errors.
To remove the dependence of cube selection on the observations,
sum this bound over the entire grid. The sum of the volume
weights is $O(1)$, uniformly in $\eta$. Each row marginal in
the integral of \eqref{eq:select} is dominated by a constant
times $\mu_I$, by bounded fibres and comparability of $y_j$
with $NX$. This constant is independent of $D,P$ and the
periods. The time multiplier in \eqref{eq:select} is bounded
by one. We have thus paid at most
\begin{equation}\label{eq:total}
 O_{\alpha,\beta,k}\left(\eta+\sum_j\sqrt{E_H(F_j,c_j)}
                    +\frac H{\eta D}\right)+o_{P\to\infty}(1).
\end{equation}
The $o(1)$ term here may depend on every parameter held fixed.
If just the first row is tested with $c_1=0$, replace only
that row and keep only its error in the sum. The new product
is then zero.

With all rows replaced, undo the cube approximation, including
the faces, for the periodic targets. Undo the residue averaging
by the same estimate \eqref{eq:hoeff} for these words. At
$y_j+s_j=p B_j((x+v)/p)$ the target is exactly
$c_j(B_j((x+v)/p)\bmod A)$. Reversing the shift and change
of variable now gives the second term of \eqref{eq:transfer}.
In particular no volume computation is needed to normalize
the main term.

The arithmetic limit in $X$ was taken first. Let $P\to\infty$
along the sequence given by recovery, then $D\to\infty$
at fixed $H,\eta$. For \eqref{eq:transfer} let $H\to\infty$,
and for \eqref{eq:onebound} take the lower limit in $H$.
Finally send $\eta$ to zero. This proves
Theorem~\ref{thm:transfer}.

%% file: short.tex
\section{Supplying the short means}\label{sec:short}

\subsection{Phases of bounded order}

The short interval results we use are those of Matom\"aki and
Radziwi\l\l. With no residue restriction and a real multiplicative
function, \cite[Theorem 1]{MR} compares short means with the
mean on the full dyadic interval, uniformly in the function.
A fixed residue condition introduces complex characters, so we
give the reduction for bounded order phases.

\begin{lem}\label{lem:finite}
Let $u$ be multiplicative with values in $\D$ and with
$u(p)^s=1$ at every prime outside a fixed finite set, for a
fixed integer $s\ge1$. The function may depend on $Y$. Write
$\bar u_Y=Y^{-1}\sum_{Y<m\le2Y}u(m)$. Then
\begin{equation}\label{eq:mr}
 \lim_{H\to\infty}\limsup_{Y\to\infty}\sup_u
 \frac1Y\sum_{Y<m\le2Y}\left|\frac1H\sum_{h<H}u(m+h)-\bar u_Y\right|^2=0 .
\end{equation}
\end{lem}

\begin{proof}
For $|t|\le Y$ minimize
\[
              \sum_{p\le Y}\frac{1-\Re(u(p)p^{-it})}{p}
\]
and write $t_*$ for a minimizer and $\Delta$ for the minimum.
Fix $0<\rho<1/3-2/(3\pi)$. By
\cite[Definition 1.6 and Theorem 1.7]{MRII}, on taking
$Y\to\infty$ first at fixed large $H$, the mean square
error in replacing the short mean by
\begin{equation}\label{eq:MRphase}
 \left(\frac1H\int_m^{m+H}v^{it_*}\dd v\right)
       \frac1Y\sum_{Y<n\le2Y}u(n)n^{-it_*}
\end{equation}
has upper limit at most $\epsilon_H\to0$, uniformly in
the functions. Indeed the theorem applies for
$2\le H\le Y^{1/2}$. For fixed $0<\delta<1/1000$ it gives
error $\delta+O(\log\log H/\log H)+o_Y(1)$ outside an
exceptional proportion $O_\rho(H^{-\delta/15})+o_Y(1)$.
The endpoint convention costs $O(1/H)$. Use boundedness,
then let $\delta$ decrease.

If $\Delta\to\infty$ we may use zero instead of
\eqref{eq:MRphase}, with another such mean square bound.
Here is the comparison. For $|t_*|>Y/2$ the integral divided
by $H$ is $O(1/H)$ by its antiderivative. If $|t_*|\le Y/2$
apply Hal\'asz's theorem in the form of
\cite[(1.2) and Corollary 1]{GS} to $u(n)n^{-it_*}$
on the prefixes of lengths $Y$ and $2Y$, with $T=Y/4$.
The frequencies $t_*+t$ for $|t|\le2T$ are in $[-Y,Y]$,
so the two minima in that bound are at least $\Delta$.
Both normalized prefix means are
\[
        \ll (1+\Delta)e^{-\Delta}+Y^{-1}
                            +(\log\log Y)/\log Y=o(1).
\]
This proves the comparison with zero. By averaging the
short means, with boundary error $O(H/Y)$, we may also
subtract $\bar u_Y$ at the cost of a constant factor
in the limiting mean square bound.

On a subsequence with $\Delta$ bounded we have
$|t_*|\log Y=O(1)$. In fact
$1-\cos(sv)\le s^2(1-\cos v)$ gives
\[
              \sum_{p\le Y}\frac{1-\cos(st_*\log p)}p=O(1).
\]
For $\sigma=1+1/\log Y$ the Euler product implies
$|\zeta(\sigma+ist_*)|\gg\log Y$. The replacement of $1/p$
by $1/p^\sigma$ up to $Y$ and the contribution above $Y$ cost
$O(1)$ by the Chebyshev bound. Prime powers also cost $O(1)$.

Here is a short verification that this forces the asserted height.
Uniformly for $1\le V\le sY$ one has
$|\zeta(\sigma+iV)|=o(\log Y)$. For $V$ bounded this follows
by compactness. For $V\to\infty$ truncate at $V^2$ by Euler
summation, with integral term and error $O(1)$. Terms up to
$V^\eps$ cost at most $\eps\log V+O(1)$. On each remaining
dyadic interval at scale $R$, the sums of $n^{-iV}$ over
subintervals are $o_\eps(R)$ by the classical van der Corput
derivative test at a fixed order $d>\max(2,1/\eps)$.
The $d$-th derivative is comparable in modulus to $V/R^d$,
which tends to zero, while $V\to\infty$. To recall the
qualitative test, if $|f^{(d)}|\asymp\Lambda$ with
$\Lambda\to0$ and $R^d\Lambda\to\infty$, the second derivative
estimate gives the base case. For $d>2$ use differencing
with a length $J$ satisfying
\[
  \max(1,1/(R^{d-1}\Lambda))\ll J\le R,\qquad
  J\to\infty,\quad J\Lambda\to0,\quad R^{d-1}J\Lambda\to\infty .
\]
Such a $J$ is obtained between the lower scale and
$\min(R,1/\Lambda)$ by geometric interpolation.
Discard steps below $\delta J$, use the test of order $d-1$
at derivative size comparable to $h\Lambda$ for the remaining
steps $h$, then let $\delta\downarrow0$.
Intervals of length $o(R)$ are trivial.
Partial summation gives $o_\eps(1)$ per dyadic interval, and
then we let $\eps$ decrease. This proves the stated zeta bound.
At bounded height the simple pole at one now gives
$|t_*|\ll1/\log Y$. Thus \eqref{eq:MRphase} is
$\bar u_Y+o(1)$ uniformly on the interval.
Every sequence has a subsequence of bounded or diverging
$\Delta$. The upper limits of the errors in both cases admit
the same bound, up to an absolute factor, proving \eqref{eq:mr}.
\end{proof}

\subsection{Fixed residue classes and a common reference mean}

Let $g_X$ be a completely multiplicative phase of order dividing
$l$ and $w$ a periodic weight as in Theorem~\ref{thm:transfer}.
At a fixed modulus $q$ consider a class $b\bmod q$. For
$d=(b,q)$ the sum of $g_X$ on that class in any interval $I$
is
\begin{equation}\label{eq:ap}
 \frac{g_X(d)}{\varphi(q/d)}
 \sum_{\chi\bmod q/d}\overline{\chi(b/d)}
          \sum_{m\in I/d}g_X(m)\chi(m).
\end{equation}
Each inner function satisfies Lemma~\ref{lem:finite} with an
order depending only on $q,l$. A short interval after division
has length $H/d$, up to two endpoint errors, and an integer
starting point is repeated at most $d$ times. The conversion
to averages contributes $1/d$ for the short interval as
well as for the full one. It follows that
\eqref{eq:mr} holds with $u(m)$ replaced by
$\ind_{m\equiv b\bmod q}g_X(m)$ and the corresponding full
dyadic mean. By summing classes for $q=AM$ we get this estimate
for $\ind_{m\equiv r\bmod A} w(m)g_X(m)$ for every $r$.
For each factor $T>0$, the upper bound at $Y=TX$ after taking
the limit superior in $X$ is independent of $T$.

For a single choice of the functions at scale $X$, two full
dyadic means on $[T X,2T X]$ and $[T' X,2T' X]$ differ by
$o(1)$ if their intersection has length $\gg X$. Compare them
to the same short means on the intersection, send $X$ to
infinity, then $H$ to infinity. A finite chain of overlapping
intervals gives this assertion for any two fixed positive
$T,T'$. Dyadic subdivision and deletion of a short prefix show
that the same means agree to $o(1)$ with the corresponding
mean on $[1,X]$. Consequently, on any subsequence where
$m_X(wg_X;r)$ converges to $c(r)$ for each $r$, the hypothesis
$E_H(wg,c)\to0$ holds. When the functions come from the
original array, the same argument works with $X$ replaced
in the summation interval by any fixed positive multiple of $X$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First take $f_{j,X}=w_j g_{j,X}$ with periodic weights of fixed
period and completely multiplicative phases of order dividing
$l$. Pass to a subsequence with all the limits of the means in
classes. Apply Theorem~\ref{thm:transfer}, first on a fixed
finite number of dyadic pieces of the prefix, then discard a
prefix of vanishing relative size. By Lemma~\ref{lem:lifts}
the target is the right side of \eqref{eq:main} up to $o(1)$.
This proves the assertion uniformly by subsequence selection.
Varying weights of a fixed period are allowed by compactness.
An additional test of $B\bmod A$ is handled by expanding it
in products of residue indicators.

For arbitrary $f_{j,X}\in\cF_l$ fix a prime cutoff $W$ and
an integer $J\ge1$. At $p\le W$ keep the exact factors
$f_{j,X}(p^{v_p(m)})$ in $w_j$, setting the weight to zero when
a valuation reaches $J$. This is a fixed period. At larger
primes choose, independently for each site and prime, an $l$-th
root of unity with expectation $f_{j,X}(p)$. Use these values
completely multiplicatively, assigning one at primes $\le W$.
The expected product agrees with the desired product except
for the discarded valuations and arguments divisible by $p^2$
for some $p>W$. By bounded fibres on the left of \eqref{eq:main}
and ordinary counting on the right, the total error is
\[
          O_{\alpha,\beta,k,A}\left(
                    \sum_{p\le W}p^{-J}+\sum_{p>W}p^{-2}\right).
\]
On the right, expectations factor because the choices at
different sites are independent. Apply the uniform estimate
for phases, then send $J$ and $W$ successively to infinity.
\end{proof}

\subsect{Existence for fixed functions}
For completeness, all the means in classes used in
Theorem~\ref{thm:main} converge when the functions in $\cF_l$
are fixed. First consider a single unrestricted mean of $f$.
If $\sum_p (1-\Re f(p))/p<\infty$, then also
$\sum_p |1-f(p)|/p<\infty$ by the polygon condition.
Indeed compare on the vertices other than one and use
convexity. The function is approximable in mean absolute value
by keeping only primes up to a fixed bound, with large
valuations discarded. The error from omitted primes $p>W$
is bounded by $\sum_{p>W}(|1-f(p)|/p+2/p^2)$ by telescoping.
This gives the mean by periodic approximation.

Otherwise, for each fixed real $t$, the partial sums of
$\sum_p (1-\Re(f(p)p^{-it}))/p$ diverge. At $t=0$
this is the assumption. For $t\ne0$ use
\[
  1-\cos(lt\log p)\le l^2(1-\Re(f(p)p^{-it})),
\]
first at the vertices and then by linearity. Convergence
would imply $|\zeta(1+1/\log X+ilt)|\gg\log X$ as above.
The divergence is uniform on each fixed compact interval
of $t$ by monotonicity of the continuous partial sums and
compactness. Apply \cite[Corollary 1]{GS} at fixed $T$
and then let $T\to\infty$ to get mean zero.

For a class modulo $q$, cap the valuations at the primes
of $q$ by discarding values with a valuation at least $J$.
At each remaining choice divide out these prime powers.
The unit part is restricted to a union of invertible
classes modulo $q$. Expand the restriction in characters.
Each $f\chi$ belongs to a class $\cF_{l'}$ with
$l'$ a common multiple of $l$ and the order of $\chi$.
The discarded density tends to zero with $J$.
This proves the assertion. In particular the logarithmic
conclusion in Corollary~\ref{cor:tw} holds for all fixed
functions in $\cF_l$.

\subsection{Dilation factors of arbitrary modulus}

\begin{proof}[Proof of Theorem~\ref{thm:bmai}]
Normalize each sequence to be bounded by one. If any has
mean absolute value tending to zero, bounded fibres suffice.
Otherwise fix one such sequence $a$, and consider
\eqref{eq:bmai}. Iterating on fixed progressions gives the
rule at each integer $d$, with factor $\theta(d)$ defined
by complete multiplicativity. Since the upper limit of the
mean of $|a|$ is positive, the rules for $p^r$ imply
$|\theta_p|\le1$. Put $g(n)=|\theta(n)|>0$.

We first claim that
\begin{equation}\label{eq:amplitude}
       \lim_{X\to\infty}\frac1X\sum_{m\le X}(|a(m)|-g(m))_+=0,
       \qquad \sum_p(1-g(p))/p<\infty .
\end{equation}
Write $S_W(m)=\prod_{p\le W}p^{v_p(m)}$. For each fixed $W$
the first limit is zero with $g(S_W(m))$ in place of $g(m)$.
Indeed truncate the valuations at a large fixed height and
apply the rule for each of the finitely many $S_W(m)$ to
the quotient, using $|a|\le1$. The discarded density tends to
zero with the truncation height. The mean of $g(S_W)$ is
$\prod_{p\le W}(1-1/p)/(1-g(p)/p)$, so divergence of the sum
in \eqref{eq:amplitude} would contradict the positive upper
mean. In the convergent case the mean of $1-g(m)/g(S_W(m))$
is at most $\sum_{p>W}(1-g(p))/(p-1)$ by summing over prime
powers. This proves \eqref{eq:amplitude}.

The upper density of $\{m:g(m)<\epsilon\}$ tends to zero as
$\epsilon\downarrow0$. In fact the ratio $g/g(S_W)$ exceeds
$1/2$ outside a set of small upper density for large $W$.
The finitely many remaining valuations may then be capped
off another set of small density. Let $f$ be $a/g$ projected
onto the closed disk. Division by $g$ away from this exceptional
set and projection, which is Lipschitz and commutes with unit
phases, give \eqref{eq:dil} for $f$ with phase $\theta/g$.
By \eqref{eq:amplitude}, $a-g f$ has vanishing mean absolute
value. By truncating the primes and valuations as above we may
therefore choose a periodic $w$, $|w|\le1$, with
\[
        \limsup_{X\to\infty}\frac1X\sum_{m\le X}
                      |a(m)-w(m)f(m)|\le\epsilon.
\]

Make the approximation at all sites. It changes the original
mean by $O_{\alpha,\beta,k}(\epsilon)$. Here $A=1$, so for
the distinguished row \eqref{eq:shortzero}, the last estimate
and boundedness give $\limsup_H E_H(w f,0)\ll\epsilon$.
Indeed each dyadic average of an absolute error is bounded by
twice the average on the prefix ending there, up to a vanishing
endpoint term. The bound is independent of its fixed dilation
factor. Apply \eqref{eq:onebound} with its period-independent
constant. Send $\epsilon$ to zero and use dyadic subdivision.
\end{proof}

%% file: criterion.tex
\section{Which slopes and intercepts give a product?}
\label{sec:criterion}

For fixed $l$, say that the product formula holds if
\[
       \frac1X\sum_{n\le X}\prod_j f_j(B_j(n))
              =\prod_j m_X(f_j)+o(1)
\]
uniformly over $f_j\in\cF_l$. We first characterize this
property. We then give a direct test for uniformity of all
residues.

\subsection{The complete residue profile}

For any positive integer $q$ put
\[
             P_{X,q}g(r)=\frac q X
                 \sum_{\substack{m\le X\\m\equiv r\bmod q}}g(m).
\]
Averages on the units carry only one character in the limit.
The point of the next lemma is that averaging on the other
classes also preserves the multiplicative form.

\begin{lem}\label{lem:profile}
Fix $q$. Let $g_X$ be completely multiplicative with
$g_X^l=1$. Along any sequence of cutoffs one can pass to a
subsequence such that $P_{X,q}g_X$ converges on all classes.
Its limit $H$ satisfies
\[
 H(r)=C G(r)\quad(r\in\N),\qquad
 H(v^l r)=H(r)\quad((v,q)=1)
\]
for a constant $C\in\D$ and a function $G\in\cF_l$.
\end{lem}

\begin{proof}
Take a subsequence along which the profiles converge and each
$g_X(p)$ with $p\mid q$ is fixed, say $g(p)$. On the units,
a nonzero Fourier coefficient at a character $\psi\bmod q$
implies
\begin{equation}\label{eq:distance}
        \sum_{p\le X}\frac{1-\Re(g_X(p)\overline{\psi(p)})}{p}
              =O(1).
\end{equation}
Indeed the mean of $g_X\overline\psi$ has modulus bounded
away from zero, hence also on some dyadic piece at scale
comparable with $X$, after further selection. In
Lemma~\ref{lem:finite} a diverging minimum $\Delta$ would
give a vanishing dyadic mean by the zero comparison.
Thus the minimum is bounded. Its minimizing height satisfies
$|t_*|\log X=O(1)$. Removing $p^{it_*}$ costs bounded squared
distance by $\sum_{p\le X}(\log p)^2/p\ll(\log X)^2$.
This proves \eqref{eq:distance}.

There can be at most one such character, and it satisfies
$\psi^l=1$ on the units. Otherwise, taking the quotient of two
characters or taking the $l$-th power in \eqref{eq:distance}
gives bounded squared distance from a fixed nonprincipal
character to one, contrary to the prime number theorem in
progressions. Here $1-\Re z=|1-z|^2/2$ on the circle.
Thus on the units $H=C\chi$ where $\chi$ is a primitive
character of conductor $f\mid q$ inducing the surviving
character. Take $C=0$, $f=1$ and $\chi=1$ if none survives.

For $d=(r,q)$ the full answer is
\begin{equation}\label{eq:profile}
 H(r)=
 \begin{cases}
 C g(d)\chi(r/d)
  \displaystyle\prod_{\substack{p^e\Vert q\\p^e\mid d}}
           \dfrac{1-1/p}{1-g(p)\overline{\chi(p)}/p},
                  & f\mid q/d,\\[6pt]
 0,               & f\nmid q/d .
 \end{cases}
\end{equation}
Use a positive representative for $r$, including for the zero
class. To verify the formula, condition on the exact valuations
at the primes of $q$ for a uniform integer in the class.
If $p^e\Vert q$ and $p^e\nmid d$, the valuation is prescribed.
If $p^e\mid d$ it is $e+j_p$, with independent limiting
probabilities $(1-1/p)p^{-j_p}$. Write the integer as $d D u$
with $D=\prod_{p^e\Vert q,\,p^e\mid d}p^{j_p}$ and $(u,q)=1$.
For each fixed choice the residues of $u$ are uniform in
the limit on the unit lifts of $(r/d)D^{-1}\bmod q/d$.
The class means of $g_X(u)$ at $X/(dD)$ agree with those
at $X$ up to $o(1)$ by Section~\ref{sec:short}.
The average of $\chi$ on the lifts vanishes unless $f\mid q/d$,
in which case it is $\chi(r/d)\overline{\chi(D)}$.
Truncating the finitely many valuations and then summing their
geometric series proves \eqref{eq:profile}. Invariance under
multiplication by $l$-th powers follows at once.

To obtain $G$ take $\chi$ on primes outside $q$ and their
powers. For $p^e\Vert q$ with $p\mid f$ put $G(p^v)=g(p)^v$
when $v\le e-v_p(f)$ and zero otherwise. For $p^e\Vert q$
with $p\nmid f$, take $g(p)^v$ for $v<e$ and
\[
                g(p)^e\chi(p)^{v-e}
                    \frac{1-1/p}{1-g(p)\overline{\chi(p)}/p}
                 \qquad(v\ge e).
\]
Multiplying the local factors gives \eqref{eq:profile}.
All values are in the convex hull of the $l$-th roots of unity
by the geometric series. This matters even at a prime when
$e=1$.
\end{proof}

\subsection{The tests available to multiplicative functions}

Let $U_A=(\Z/A\Z)^\times$ and let $U_A^l$ be its subgroup of
$l$-th powers. On $(\Z/A\Z)^k$ act separately on each coordinate
by $U_A^l$. For $A=1$ there is just one orbit.

\begin{thm}[Finite criterion]\label{thm:criterion}
The product formula holds if and only if
\begin{enumerate}
\item $\alpha_1,\ldots,\alpha_k$ are linearly independent
over $\Q$, and
\item every orbit $O$ of the indicated action has
$\pi(O)=|O|/A^k$.
\end{enumerate}
Necessity already holds for the product formula for all fixed
functions in $\cF_l$. For $l=2$ it suffices to test real
multiplicative functions bounded by one.
\end{thm}

\begin{proof}
First assume that the slopes have rank $r<k$. Let
$L=\{v\in\Z^k:v\cdot\alpha=0\}$, a saturated lattice of
rank $k-r$. Let $u=\{\alpha n+\beta\}$ be the vector of
fractional parts. For every sufficiently large prime $p$,
given $u$, the limiting conditional law of $B\bmod p$ is
uniform on a translate of $L^\perp\bmod p$, of size $p^r$.
In fact the integer translations modulo $p$ preserving the
orbit closure are annihilated by the vectors $v$ with
$v\cdot\alpha\in p\Z$. Their reductions are exactly those
of $L$. If $\sum\Z\alpha_j$ contains a positive integer, choose
a vector $\nu$ giving the least one, $A$. For $p\nmid A$,
subtract a multiple of $p\nu$ from each such $v$ to put it
in $L$. If there is no positive integer in the group the claim
is immediate. The finite fibre over $u$ is a coset of this
translation group, with uniform measure.

The fibre contains zero modulo $p$ exactly when
$v\cdot(\beta-u)=0$ for a fixed basis of $L$, as these integer
quantities are bounded independently of $p$. Thus the frequency
that $p$ divides every $B_j$ is $c p^{-r}$ for some $c$
independent of large $p$. It cannot equal $p^{-k}$ for all
such primes. But $\ind_{p\mid m}=1-\ind_{(p,m)=1}$ is a
difference of allowed real multiplicative tests. Expanding
the product would give precisely $p^{-k}$. This proves
the necessity of the first condition.

For $p^e\Vert A$, a local orbit is specified by
$v=\min(v_p(m),e)$ and, when $v<e$, the coset of $m/p^v$ in
the units modulo $p^{e-v}$ modulo their $l$-th powers.
Valuation tests are linear combinations of $1$ and
$\ind_{p^d\nmid m}$ for $d\ge1$. A character of the unit
quotient gives a completely multiplicative phase of order
dividing $l$ by assigning value one at $p$. On the specified
valuation it reads the required unit part. Expand the coset
indicator in these characters and multiply the local expansions
over the prime divisors of $A$. Each resulting summand, apart
from a scalar, is an allowed multiplicative function. When
$l=2$ the characters are real. Thus the product formula
tests every orbit and gives the second condition.

For sufficiency we prove that, uniformly in $\cF_l$,
\begin{equation}\label{eq:blind}
             m_X(f;b^l r)=m_X(f;r)+o(1)\qquad(b\in U_A).
\end{equation}
For completely multiplicative phases of order dividing $l$
this is Lemma~\ref{lem:profile}. Its subsequence formulation
gives uniformity since any sequence of failures would persist
on a further subsequence.

In the randomization proof of Theorem~\ref{thm:main}, the
periodic weights from the small primes depend only on capped
valuations. They are invariant under units of a common period.
Enlarge the modulus to include this period and lift $b$ to a
unit there. The phase result on the lifted classes, expectation
and removal of the truncations give \eqref{eq:blind}.
Now apply \eqref{eq:main}. The orbit mass condition allows
replacement of $\pi$ by the uniform measure to error $o(1)$.
This proves the theorem.
\end{proof}

\subsection{Uniformity at every modulus}

Requiring the formula for every fixed $l$ is equivalent to
requiring independence of the slopes and full uniformity of
$\pi$, by taking $l$ divisible by the exponent of $U_A$.
Lemma~\ref{lem:lifts} then gives joint uniformity at every
modulus. The latter condition admits a description without
any orbit counts.

\begin{prop}\label{prop:uniform}
Suppose the slopes are linearly independent over $\Q$.
If $A=1$ there is joint uniformity at every modulus. For
$A>1$ take $\nu$ in \eqref{eq:relation} and let $d$ be
the number of its nonzero entries. If $d=1$ joint uniformity
fails. For $d\ge2$ it holds exactly when at least one of
the following conditions holds.
\begin{enumerate}
\item Some \emph{nonzero} entry of $\nu$ is divisible by $A$.
\item $A=2$ and $\nu\cdot\beta\in(d+1)/2+\Z$.
\end{enumerate}
\end{prop}

\begin{proof}
It suffices to test $\pi$. For $d=1$ the active slope is
$A/\nu_i$ with $\nu_i>0$ coprime to $A$. The frequencies of
its residues modulo $A$ are multiples of $1/\nu_i$, so cannot
all be $1/A$.

Take $d\ge2$. The distribution of $B\bmod A$ is invariant
under integer translations $b$ with $\nu\cdot b=0\bmod A$.
Indeed these preserve the Haar coset of the vector before
rounding. Thus one only has to test the frequencies $-b\nu$,
$1\le b<A$, with $b$ now a scalar. Write
$\e(t)=e^{2\pi i t}$ and $\tau=\nu\cdot\beta$. We have
\begin{equation}\label{eq:fourier}
 \E_\pi\e(-b\nu\cdot B/A)
  =\sum_{m\in\Z}\e(-(m+b/A)\tau)
    \prod_{\nu_i\ne0}\int_0^1\e((m+b/A)\nu_i x)\,\dd x .
\end{equation}
Indeed $u=\{\alpha n+\beta\}$ has limiting Haar law on the
fibre $\nu\cdot u=\tau\bmod1$ and $\nu\cdot B=An+\tau-\nu\cdot u$.
To integrate over the fibre, use a Fej\'er kernel in
$\nu\cdot u-\tau$ on the full torus. All active coordinates
have continuous marginal on each fibre because at least two
coefficients are nonzero. Thus the cuts of the cube have zero
measure there and the fibre integral is continuous in the
fibre parameter by local translation. The resulting series is
absolutely convergent, giving \eqref{eq:fourier}.

A nonzero coefficient divisible by $A$ kills every product
in \eqref{eq:fourier}. Otherwise take $b=1$. The numerators
after integration are all independent of $m$ and nonzero.
If $A\ge3$, the sum of the moduli of all terms except $m=0$
divided by the modulus of that term is
\[
               \sum_{m\ne0}|1+mA|^{-d}
                   \le\sum_{n\ge2} n^{-2}<1,
\]
since the absolute values are distinct integers at least two.
This prevents uniformity.

For $A=2$ the active coefficients are now odd. Pairing the
terms $m,-m-1$ leaves a nonzero constant times
$\sum_{n\ge1,\ n\ {\rm odd}}n^{-d}\cos(n\pi\tau)$ for even $d$,
or the corresponding sine series for odd $d$. Their zeros
are precisely those of $\cos(\pi\tau)$ and $\sin(\pi\tau)$
respectively. To see this integrate $z/(1-z^2)$ for
$z=\exp(-t+i\pi\tau)$ against $t^{d-1}\dd t/\Gamma(d)$
on $t>0$. Its real and imaginary parts are positive multiples
of the respective cosine and sine of $\pi\tau$. This gives
the second condition.
\end{proof}

%% file: moving.tex
\section{Slopes that vary with the cutoff}\label{sec:moving}

The distinction between two types of relation is particularly
visible if the slopes can change. A relation with zero can
prevent the reduction to periodic functions. A relation with a
nonzero integer can affect which residue classes to average.

Write $B_{j,X}(n)=\lfloor\alpha_{j,X}n+\beta_{j,X}\rfloor$.
Keep $k,l$ fixed, the slopes in a compact subinterval of
$(0,\infty)$ and the intercepts in a bounded set. Put
\[
  T_X(f)=\frac1X\sum_{n\le X}\prod_j f_j(B_{j,X}(n)),\qquad
  T_X(P_{X,q}f)=\frac1X\sum_{n\le X}
                         \prod_j P_{X,q}f_j(B_{j,X}(n)).
\]
As before omit terms with a nonpositive argument. We use the
following separation condition at the length of the sum,
\begin{equation}\label{eq:hom}
        X|v\cdot\alpha_X|\longrightarrow\infty
                          \qquad(0\ne v\in\Z^k).
\end{equation}

\begin{thm}[Moving slopes]\label{thm:moving}
\leavevmode
\begin{enumerate}
\item Under \eqref{eq:hom}, for any sequence of positive integers
$Q_i$ eventually divisible by each fixed positive integer,
\begin{equation}\label{eq:cofinal}
    \lim_{i\to\infty}\limsup_{X\to\infty}\sup_{f_j\in\cF_l}
       |T_X(f)-T_X(P_{X,Q_i}f)|=0 .
\end{equation}
For example take $Q_i=\operatorname{lcm}(1,\ldots,i)$.
If $X\|v\cdot\alpha_X\|_{\R/\Z}\to\infty$ for all nonzero $v$,
one can take just the modulus one.
\item For arbitrary such arrays of slopes and intercepts, the
formula $T_X(f)=\prod_j m_X(f_j)+o(1)$ holds uniformly over
$f_j\in\cF_l$ if and only if for every fixed $q$ and every
orbit $O$ of the coordinatewise action of $U_q^l$,
\begin{equation}\label{eq:moborbit}
       X^{-1}\#\{n\le X:B_X(n)\bmod q\in O\}
                            \longrightarrow |O|/q^k .
\end{equation}
In particular \eqref{eq:moborbit} implies \eqref{eq:hom}.
\end{enumerate}
\end{thm}

The inner limit superior in \eqref{eq:cofinal} is taken with
the modulus fixed. We do not estimate how fast it can grow with
$X$. To see the scale of a resonance, take zero intercepts and
\[
       \alpha_{1,X}=\sqrt2,\qquad
       \alpha_{2,X}=\sqrt2+2+c/X,\qquad 0\le c\le1 .
\]
At time $t=n/X$ the two parities agree for a fraction $1-ct$
of the fractional parts of $\sqrt2\,n$. Those fractional parts
are uniform independently of $t$ and the first parity.
Thus both integers are odd with limiting probability $1/2-c/4$.
For $\sqrt2+2+X^{-1/2}$ in the second row the probability
tends to $1/4$ and all the products factor. Indeed the stronger
condition of part~1 holds.

\subsection{The limiting rotation and its finite coordinates}

Start on any sequence of cutoffs. Extract the limits
of $X(v\cdot\alpha_X-d)$ in the extended real line for all
$(v,d)\in\Z^k\times\Z$. The $v$ for which a finite limit occurs
form a group $R$. The corresponding integer $d=\kappa(v)$ is
unique and $\kappa$ is a homomorphism. Impose the equations
\[
          v\cdot\alpha'_X=\kappa(v)\qquad(v\in R)
\]
exactly by changing the slopes by $O(1/X)$. Indeed solve on a
basis of $R$ by a fixed right inverse. Pass to limits of
$\alpha'_X,\beta_X$ and $\delta_X=X(\alpha_X-\alpha'_X)$.
The projection has created no new relation to an integer at
distance $O(1/X)$.

For any fixed $m$, the points $\alpha'_X n\bmod m$ have
limiting Haar law on the subgroup with annihilator
\begin{equation}\label{eq:ann}
                  \{v\in R:\kappa(v)\in m\Z\}.
\end{equation}
This law is independent of time $t=n/X$ on each fixed bounded
interval. Indeed for any other character the geometric sum
divided by $X$ tends to zero. If the corresponding distance
to an integer times $X$ stayed bounded on a subsequence, some
fixed integer would give a finite extracted limit.

Write $u=\{\alpha'_X n\}$, $y=\lfloor\alpha'_X n\rfloor$.
A coordinate of the limiting rotation has finite image if and
only if some nonzero multiple of its coordinate vector belongs
to $R$. In this case its projected slope is exactly a fixed
rational. All other coordinates are uniform on the circle,
even when the limit of the corresponding slopes happens to
be rational. Given $u,t$, the lifts $y\bmod m$ are uniform on
the fibre. The actual integer parts are
\begin{equation}\label{eq:drift}
             B_X(n)=y+\lfloor u+\beta_X+\delta_X t\rfloor .
\end{equation}
For a uniform coordinate, the cuts of the last floor have
measure zero by independence of time. For a finite coordinate
and each possible fractional part, the correction is a bounded
integer step function of $t$ with boundedly many jumps on the
interval. Extract their limiting positions and the values on
the intervening intervals. This can be done on all fixed
compact intervals by diagonal selection. It records the value
even when an intercept approaches an integer from below.
The same choices work at every modulus. Denote the resulting
correction by $C(u,t)$.

Let $L=\ker\kappa$, a saturated lattice of rank $k-r$, say.
Indeed $av\in L$ with $a\ne0$ gives $Xv\cdot\alpha_X=O(1)$.
For all large primes $p$, the reductions of \eqref{eq:ann} with
$m=p$ equal the reductions of $L$. If $\kappa(R)=A\Z$ with
$A>0$, subtract an integral multiple of $p\nu$, where
$\kappa(\nu)=A$, as in Theorem~\ref{thm:criterion}.
If $\kappa=0$ the conclusion is immediate.
Thus there are $p^r$ lifts. The fibre after correction contains
zero exactly when
\[
               v\cdot(C(u,t)-u)=0
                        \qquad(v\text{ in a fixed basis of }L).
\]
Indeed these quantities are bounded integers on $0<t\le1$,
and the fibre is specified modulo $p$ by this basis. It follows
that the limiting frequency of $p$ dividing every $B_{j,X}(n)$
is $c p^{-r}$ with $c$ the same for all sufficiently large
primes. Under \eqref{eq:moborbit} this must equal $p^{-k}$,
so $L=0$. Starting on any sequence witnessing a failure of
\eqref{eq:hom} would give $L\ne0$. This proves the implication
in part~2.

\subsection{A fixed modulus on the chosen subsequence}

Assume \eqref{eq:hom}. Then $\kappa$ is injective.
Either $R=0$, in which case put $A=1$, or $R=\Z\nu$ with
$\kappa(\nu)=A>0$. In the latter case
$\gcd(A,\nu_1,\ldots,\nu_k)=1$ by the definition of $R$.
We claim on the extracted sequence that
\begin{equation}\label{eq:subsequence}
                  T_X(f)=T_X(P_{X,A}f)+o(1)
\end{equation}
uniformly in the functions. The extraction of $A$ depends
only on the slopes.

First use $\alpha'_X$ and fixed intercepts. We detail why the
proof of Theorem~\ref{thm:main} applies on these arrays.
\begin{enumerate}
\item In Lemma~\ref{lem:lifts} with $x$ in any class modulo
$m$, the limiting annihilator is $R$ by the same geometric
sum calculation. The fibres are those of case I or of
\eqref{eq:relationmod}. For fixed $P,D$ the offsets in
\eqref{eq:rule} have the limiting law obtained by taking
the limiting coefficients there. Cuts in a continuous
coordinate have measure zero. At a finite coordinate the
slope is already fixed. The normals in the tiling argument
can therefore be taken fixed. The identity
$\nu\cdot\alpha'_X=A$ holds before and after taking limits.
\item For every ratio $t_X$ of two different projected rows
we have $X\|h t_X\|_{\R/\Z}\to\infty$ for every fixed integer
$h\ge1$. Otherwise a fixed rational approximation at distance
$O(1/X)$ would contradict \eqref{eq:hom}. Thus the
equidistribution bound used to discard repeated labels in
Section~\ref{sec:sampling} holds for each fixed prime. Any
exact collisions of two sites have density tending to zero
by the same test, since a collision forces $t_X m$ to be an
integer. The bounded fibre constants are uniform. In the
coding of the inverse branches and the return weights the
numbers of cutting planes are $O(H)$ in fixed dimension
with constants uniform on our compact set. At each $X$ the
entropy in \eqref{eq:free} only needs the number of words
for that $X$. The inverses of the initial slopes give
cutoffs comparable with $X$, with limiting ratios after
extraction. The shift moments used in the entropy argument
hold at those cutoffs by boundedness.
\item The single-integer laws, recovery and short means do
not involve the projected slopes. The windows in
Section~\ref{sec:windows} can be chosen for the whole compact
range. The domination of the individual row marginals follows
as before by the uniform fibre bounds. The estimates after
residue averaging are thus unchanged. This proves
\eqref{eq:subsequence} for the projected slopes with fixed
intercepts, also on any fixed interval of time. For the latter
assertion use differences of prefixes, keeping the same class
means by Section~\ref{sec:short}.
\end{enumerate}

Now include the drift in \eqref{eq:drift}. Cut $(0,1]$ at all
limiting jumps of the finite coordinates and into intervals of
length at most $\epsilon$. In each interval freeze the intercepts.
For a continuous coordinate take the limiting correction to the
intercept at one interior time. The mismatch of the integer
parts has limiting upper density $O(\epsilon)$ in total by
uniformity and independence of time. For a finite coordinate
take a fixed intercept giving all the required integer
corrections at the finitely many fractional parts. Such a
choice exists since for large $X$ the value at one interior
time gives exactly that vector. The discrepancy here has
density tending to zero. These errors also suffice for the
right side of \eqref{eq:subsequence}, since $A$ is fixed.
Apply the interval assertion and let $\epsilon$ decrease.
This proves \eqref{eq:subsequence}. Under the stronger
condition of part~1 every extraction gives $R=0$.

Necessity of \eqref{eq:moborbit} follows by the orbit tests
of Theorem~\ref{thm:criterion} at any fixed modulus. For
sufficiency use \eqref{eq:subsequence}, which is available
since \eqref{eq:hom} has now been proved. Use \eqref{eq:blind}
at $A$ and replace the orbit masses by their uniform values.
The resulting expression is the product of the ordinary
means up to $o(1)$, proving part~2.

\subsection{One sequence of moduli for all arrays}

We finally remove the extraction in part~1. Suppose
\eqref{eq:cofinal} fails. There are arbitrarily large $i$ with
a discrepancy bounded below at arbitrarily large $X$ for
$q=Q_i$. Use the randomization of Section~\ref{sec:short}.
The reduction to $f_j=w_j g_{j,X}$ costs as little as desired
on both sides by taking fixed large truncations. Indeed
for any function $a$ on the prefix,
\[
  \frac1X\sum_{n\le X}|P_{X,q}a(B_{j,X}(n))|
       \ll (1+q/X)\frac1X\sum_{m\le X}|a(m)|
\]
by bounded fibres. Each projected disk-valued factor is
bounded by $1+q/X$. Independence of the randomizations between
rows again permits a choice retaining the discrepancy.

For each such $i$ taken sufficiently large, $q$ contains the
periods of the $w_j$. Pass to a subsequence in $X$ with the
weights converging on their periods. By
Lemma~\ref{lem:profile}, each $P_{X,q}f_j$ then converges
uniformly on all integers to $C_{j,i}G_{j,i}$ with
$G_{j,i}\in\cF_l$. Indeed multiply the model there by the
limiting weight. This weight is multiplicative and depends
only on the valuations at the finitely many small primes.
It has admissible values there, including zero at a truncation.
The convex hull is closed under products, by taking independent
random roots of unity with prescribed means. Select a diagonal $X_i$ with $Q_i/X_i\to0$ and
all these approximations accurate to $o(1)$.

Apply \eqref{eq:subsequence} on this diagonal to both the
original functions and their models, bringing out the
constants. The same fixed $A$ works, and $A\mid Q_i$
eventually. Counting lifts gives
\[
     P_{X_i,A} P_{X_i,Q_i}f_j
        =P_{X_i,A}f_j+O(Q_i/X_i).
\]
Thus the two expressions have difference tending to zero on
a further subsequence, a contradiction. This finishes the
proof of Theorem~\ref{thm:moving}.

%% file: gowers.tex
\section{Gowers uniformity of the error}\label{sec:gowers}

A sequence may have mean zero and still have a large Fourier
coefficient. For instance, if $\alpha$ is irrational,
$\ind_{\lfloor\alpha n\rfloor\ {\rm odd}}-1/2$ has nonzero
coefficient at $\alpha/2$, by integration over a circle of
length two. Thus even in case I the product of the global
means need not describe the sequence in a uniformity norm.
The class averages in \eqref{eq:cofinal} do give such a
description.

\subsection{The approximation}

Use the assumptions and notation of
Theorem~\ref{thm:moving}(1), including \eqref{eq:hom}.
Set
\[
 R_{X,q}(n)=\prod_j f_j(B_{j,X}(n))
                   -\prod_j P_{X,q}f_j(B_{j,X}(n))
\]
and use zero at invalid arguments. For the interval Gowers
norm we use the convention of \cite[Section 1]{GTZ}.
Equivalently extend by zero to a cyclic group of order
greater than $2^{s+1}X$ and divide the group norm by that
of the interval indicator. The group norm to the power $2^s$
is the average over $x,h_1,\ldots,h_s$ of
\[
        \prod_{\omega\in\{0,1\}^s}
              \cC^{|\omega|}a(x+\omega\cdot h).
\]

\begin{thm}\label{thm:gowers}
For every fixed $s\ge2$,
\begin{equation}\label{eq:gowers}
 \lim_{i\to\infty}\limsup_{X\to\infty}\sup_{f_j\in\cF_l}
              \|R_{X,Q_i}\|_{U^s([1,X])}=0 .
\end{equation}
The same holds with the norm replaced by the supremum of
\begin{equation}\label{eq:nil}
       \left|\frac1X\sum_{n\le X} R_{X,Q_i}(n)
                              F(g(n)\Gamma)\right|
\end{equation}
on any fixed nilmanifold $G/\Gamma$ as specified below, with
fixed bounds on the Lipschitz norm and polynomial degree.
\end{thm}

Here $G$ is a connected simply connected nilpotent Lie group,
$\Gamma$ a discrete cocompact subgroup, and $F:G/\Gamma\to\D$.
We take any fixed smooth metric on the compact quotient.
The map $g:\Z\to G$ is polynomial in logarithmic coordinates.
Only the degree is bounded. In particular the coefficients
may vary with $X$. Such maps are polynomial sequences for a
rational filtration obtained by repeating each term of the
lower central series sufficiently many times. Indeed factors
$\exp(A n^j)$ are polynomial for this filtration when the
first term is repeated up to $j$. Factoring a polynomial
in coordinates of the second kind uses only bounded degrees
by the finite group law. Products are polynomial by
\cite[Section 6]{GT}.

For a single multiplicative function the higher order
structure theory of Frantzikinakis and Host
\cite[Theorems 1.1, 2.2 and 2.5]{FH} includes approximate
periodicity of a structured part, orthogonality to irrational
nilsequences and Gowers uniformity of aperiodic functions.
Here the sequence to be approximated is itself a product on
different grids. For example, if in just one row all the
fixed class means tend to zero, then the whole product has
vanishing Gowers norms of all fixed orders, even if the other
functions vary arbitrarily in $\cF_l$. Indeed for each fixed
$q$ the product of projections then tends to zero uniformly.

We prove the assertion on \eqref{eq:nil}. The inverse theorem
\cite[Conjecture 1.2 and Theorem 1.3]{GTZ} then gives
\eqref{eq:gowers}. For a contradiction, take $Q_i/X\to0$
on a diagonal of failures, so a fixed constant bounds
$R_{X,Q_i}$. One can increase the order to at least four
by monotonicity on a common cyclic group of sufficiently
large comparable size, since the norms of the interval
indicator are bounded below. The inverse theorem gives a
correlation bounded away from zero on one of finitely many
models. A linear orbit with any starting point is included
in our polynomial convention.

\subsection{The reduction needed for a weight}

Take any sequence of cutoffs and weights
$w_X(n)=F_X(g_X(n)\Gamma)$ from \eqref{eq:nil}. By compactness
we can take $F_X=F$ up to an error tending uniformly to zero.
We will show that, for each $\epsilon>0$, there is a further
subsequence and an integer $A_0$ such that for every fixed
multiple $q$ of $A_0$,
\begin{equation}\label{eq:weighted}
 \limsup_X\sup_{f_j\in\cF_l}
          \left|\frac1X\sum_{n\le X}w_X(n)R_{X,q}(n)\right|
                                 \le\epsilon .
\end{equation}
This suffices by the diagonal argument at the end of
Section~\ref{sec:moving}. In fact, in a proposed sequence of
failures for \eqref{eq:nil}, make the same randomization
and selection of models $C_{j,i}G_{j,i}$. The weights are
bounded by one throughout those steps. On the resulting
diagonal apply \eqref{eq:weighted} at $q=A_0$ to both arrays,
using $A_0\mid Q_i$ eventually. The same counting of lifts
bounds the discrepancy by $2\epsilon+o(1)$ in the upper limit.
Choose $\epsilon$ small compared with the original failure.

It is enough to prove \eqref{eq:weighted} for each member
of a fixed finite sum of weights. One takes successive
subsequences, a common multiple of the resulting integers
and suitably small errors. We can also work on a fixed
progression and a fixed interval of time $n/X$. On writing
$n=d m+r$, the slopes become $d\alpha_X$, the intercepts
$\beta_X+r\alpha_X$. The separation condition remains true
with $X/d$ in place of $X$. The reference class means at
$X/d$ agree to $o(1)$ with those at $X$, for each fixed
modulus, by Section~\ref{sec:short} including its
randomization argument. The same observation applies to
differences of prefixes. Thus periodic factors and continuous
functions of time may be inserted after partitioning into
progressions and intervals, to any fixed accuracy.
On each progression apply the extraction of
Section~\ref{sec:moving} to the \emph{new} slopes.
The integer $A$ there is allowed to change. The argument
for weighted sums takes a common multiple only after the
finitely many progressions and intervals have been specified.

We need the following two details concerning the original
transfer.
\begin{enumerate}
\item A weight from \eqref{eq:nil} can be kept during the
passage to the predicted letters in Section~\ref{sec:recovery}.
Indeed for each fixed accuracy its length $H$ words have a
net in supremum norm of polynomial cardinality in $H$, uniformly
in the orbit. This is the net calculation of
\cite[Section A.1, p.~42]{V}. Translate the origin of the
polynomial first. Reduce its Taylor coefficients successively
to compact sets by right multiplication by lattice polynomials
$\gamma_j^{\binom nj}$ with $\gamma_j\in\Gamma\cap G_j$
in the chosen filtration. This preserves earlier coefficients.
Evaluation from the resulting bounded coordinates on a block
has derivatives of polynomial size in $H$ by the group law
and a right invariant metric. A mesh of inverse polynomial size
suffices.

After the inverse branches of Section~\ref{sec:inverse} this
requires a net on $O(H)$ positions and one of polynomially many
lists of increments. In \eqref{eq:free} include for each fixed
$d$ the index of an approximating word. Keep the exact branch
and validity indicators separately. The estimate \eqref{eq:free}
still holds. The error in \eqref{eq:extract} costs at most a
constant times the mesh accuracy by unbiasedness, so it can be
sent to zero last. No single discretization of the infinite
weight sequence is required.
\item For the projected slopes and fixed intercepts, a
continuous function on $[0,1]^k$ of the fractional parts of
the Beatty arguments can be inserted in
\eqref{eq:subsequence}, also with prescribed residues of the
$B_j$ at a fixed modulus. Use for $q$ any multiple of $A$
and of the prescribed modulus. To see this, use the short
means in classes modulo $q$ throughout
Section~\ref{sec:windows}, taking $L_0=qM$. In
Section~\ref{sec:layers} keep the original $A$ in
\eqref{eq:plane} and \eqref{eq:eliminate}, refining the split
of each cube to classes modulo $q$. At the position read by
\eqref{eq:rule}, the residue is accessible from $p^{-1}(y_j+s_j)$
and the fractional part is exactly
\begin{equation}\label{eq:inside}
          \beta_j+(u_j+\alpha_j v-s_j)/p .
\end{equation}
This function can be inserted in the resampling argument,
since for prescribed words it only adds a bounded factor
of the same data. More precisely one inserts the continuous
test evaluated at all the coordinates in \eqref{eq:inside}.
At fixed $v$ in case I or after \eqref{eq:eliminate} in
case II, the variation of \eqref{eq:inside} in an inside
cube is $O(\eta+1/N)$. Freeze the test there by uniform
continuity and undo this operation for the targets.
In the initial projection the fractional part weight is
handled by rotation nets, or by the first observation
on continuous pieces. For instance one can approximate the test on a
grid of sufficiently fine half-open rectangles. All cut and
validity indicators are encoded exactly by the polyhedral
coding in Section~\ref{sec:inverse}, including at a face. For the drift in
\eqref{eq:drift} use the same freezing argument as before.
On a finite coordinate choose the realizing intercept at the
interior time with its value arbitrarily close to the limiting
intercept there. This is possible by taking a sufficiently
late member of the subsequence. On intervals with the same
floor values, the fractional parts then change by $O(\epsilon)$
for time mesh $\epsilon$.
\end{enumerate}

In the cancellation cases below we can always work with the
projected slopes and fixed intercepts before applying
\eqref{eq:select}. Indeed a bounded external weight costs
nothing in the estimate for the set of mismatches when the
drift is frozen. Restriction to a time interval just restricts
the time indicator in that formula, using
$(x+v)/(pX)=x/(pX)+O(1/X)$. The time marginal gives zero
mass to its endpoints. A prefix $n\le\delta X$ costs $O(\delta)$
in the upper limit and may again be removed. To reach \eqref{eq:select} for the original
functions, first use the randomization of Section~\ref{sec:short}
with fixed truncations, then the weighted projection above and
recovery over the large primes. No short mean estimate is needed
at this stage. For the product of class models at a fixed $q$
one can instead use the exact periodic readings at
$p^{-1}(y_j+s_j)\bmod q$. Only $y\bmod q$ and the fixed model
coefficients are needed for that record. These coefficients can
be assumed convergent by further selection.

\subsection{Polynomial phases on the circle}

Consider $\e(P_X(n))$ with $\e(t)=\exp(2\pi i t)$ and $P_X$
a real polynomial. Start at the highest degree $d\ge2$ with
coefficient $\theta_X$. If on a subsequence it is within
$O(X^{-d})$ modulo one of a fixed rational, extract the limit
of the rescaled error. This removes that degree by a periodic
factor and a continuous function of time, with uniform error
$o(1)$. Otherwise
\[
                    X^d\|a\theta_X\|_{\R/\Z}\to\infty
                              \quad(0\ne a\in\Z).
\]
In this case the weighted average of the original product
tends to zero. We spell out the additional randomization at
the large primes, since a version for noncommutative groups
will finish the proof.

Fix the primes of $\cP$ in \eqref{eq:select}, and put
$W=\prod_{p\in\cP}p$. The external weight in the $p$ summand
is read at $(x+v)/p$ when $p\mid x+v$. Condition on
$x\bmod W$. Each contributing $p$ has just one possible
$v=v_p$ since $0\le v<DP\le p$. On this progression
\[
                        \theta_X x^d\bmod W^d
\]
is uniform in the limit independently of time and all needed
polynomial coordinates of smaller degree, after passage to
any joint limit. These include the
lower terms in $P_X((x+v_p)/p)$ and the rotation data used in
\eqref{eq:select}. Indeed any joint character involving the
displayed variable has vanishing average by the one-parameter
quantitative Leibman theorem on the circle
\cite[Theorem 2.9]{GT}, applied to the top coefficient.
Progression steps and moduli here are all fixed as $X\to\infty$.
Condition also on its fractional part. By the Chinese remainder
theorem the residues of its integer part modulo $p^d$ are
independent uniform variables. Thus the weights include
independent centered phases, one per contributing prime.
For a fixed record of the observation words each summand
after the average over $v$ is bounded by a constant.
Apply \eqref{eq:hoeff} and then select the actual record,
as in Section~\ref{sec:layers}. This proves the cancellation.
It applies also to arbitrary periodic tests of the readings
at a fixed modulus, since these use only the rotation data
and fixed residues. In particular it applies to their models
$P_{X,q}f_j$.

For degree one the same argument works with $W$ if
\[
       X\|a\theta_X+v\cdot\alpha_X\|_{\R/\Z}\to\infty
            \qquad(0\ne a\in\Z,\ v\in\Z^k).
\]
Use geometric sums in place of the polynomial estimate,
clearing all fixed denominators. Otherwise, after extraction
and choice of bounded representatives,
\[
         a\theta_X=b+v\cdot\alpha_X+\tau/X+o(1/X)
\]
with $a>0,b,v$ fixed and integral and $\tau$ real.
In this alternative use the slopes prior to projection,
as a change by $O(1/X)$ contributes a phase in time.
Write $\alpha_{j,X}n=B_{j,X}(n)+
\{\alpha_{j,X}n+\beta_{j,X}\}-\beta_{j,X}$.
The weight now uses just time, residues modulo $a$ of $n$
and the integer parts, and a continuous function of the
fractional parts, up to a constant phase and $o(1)$.
The two observations above give \eqref{eq:weighted}.
This treats all polynomial phases, and hence all abelian
groups by uniform trigonometric approximation.

\subsection{A qualitative factorization for joint orbits}

We give the consequence of \cite[Theorem 2.9]{GT} that
we need. Only one parameter occurs here. The erratum
\cite{GTe} discusses the separate multiparameter theorem.
In horizontal coordinates we identify the quotient by the
commutator group with a real vector space and the projected
lattice with its integer lattice. Rational subgroups below
are connected and closed. Their intersection with the lattice
is cocompact.

\begin{lem}\label{lem:factor}
On a further subsequence any polynomial array of bounded
degree can be written
\begin{equation}\label{eq:factor}
        g_X(n)=\epsilon_X(n)h_X(n)\gamma_X(n)
\end{equation}
with a fixed rational subgroup $H\le G$ and the following
properties.
\begin{enumerate}
\item The logarithmic coordinates of $\epsilon_X$ are
polynomials in $n/X$ with bounded convergent coefficients.
Those of $\gamma_X$ are rational polynomials in $n$ with
bounded denominators in a rational basis. Its image in
$G/\Gamma$ is periodic with bounded period and values in
a fixed finite list.
\item The arrays $h_X$ are polynomial in $H$ and totally
equidistributed there, also on every fixed cover of the
lattice. That is, on each fixed progression and each fixed
interval for $n/X$ of positive length, the limiting law
in $H/\Lambda$ is Haar for any lattice $\Lambda$ commensurable
with $H\cap\Gamma$.
\item Any integral horizontal form vanishing on the projection
of $H$ gives, on $g_X$, a polynomial whose coefficient of
degree $j\ge1$ has distance $O(X^{-j})$ from rationals of
bounded denominator.
\end{enumerate}
Consequently the limiting law of the orbit, also with time,
is invariant under left translations by $H\cap Z(G)$,
where $Z(G)$ denotes the center.
\end{lem}

\begin{proof}
If no nonzero integral horizontal form has the coefficient
property in part~3 on any subsequence, take $H=G$ and both
outside factors trivial. Indeed failure of equidistribution
on an interval and progression would give a fixed nonzero
horizontal character of bounded smoothness norm there by
\cite[Theorem 2.9]{GT} and subsequence selection. This says
that its coefficients in the binomial basis, at order $j$,
are within $O(X^{-j})$ of integers. Converting to ordinary
coefficients and undoing the affine parametrization preserves
this assertion with bounded denominators. In fact each
contribution from order $i\ge j$ to order $j$ uses a shift
of size $O(X)$ to the power $i-j$, and all denominators
come from fixed factorials and progression steps.
Commensurable lattices are covered by clearing a fixed
denominator in the character.

Otherwise extract such a form, made primitive, written as
a real homomorphism $\rho$ integral on the lattice.
Write
\[
     \rho(g_X(n))=s_X(n/X)+z_X(n)
\]
with bounded coefficients in $s_X$ and rational coefficients
of bounded denominators in $z_X$. At order zero just split
off the integer part. Choose a rational Lie algebra vector
$Y$ with $\rho(\exp Y)=1$. Then
\[
          \exp(-s_X(n/X)Y)\,g_X(n)\,\exp(-z_X(n)Y)
\]
is a polynomial array in the proper rational subgroup
$\ker\rho$. Its degree is bounded by the finite
Baker--Campbell--Hausdorff formula. Iterate in that subgroup,
multiplying the outside factors on their respective sides.
The same formula preserves both types of coefficient bounds.
Extract limits on the left. On the right, a common multiple
of the denominators, enlarged for the rational group law,
gives a period modulo the lattice. Indeed for a sufficiently
divisible fixed $a$, all Mal'cev coordinates of
$\gamma_X(n)^{-1}\gamma_X(n+a)$ are integers by polynomial
expansion in $a$ with zero constant term. Reduction to the
fundamental box by right lattice elements also leaves
coordinates of bounded denominator, giving a finite list.
Part~3 follows from the polynomial identity \eqref{eq:factor}
before reduction modulo the lattice.

On each residue of the final period take the fixed right coset
representative $\gamma$ from this list, passing to a further
subsequence. Use part~2 with
$\Lambda=H\cap\gamma\Gamma\gamma^{-1}$, commensurable by
rationality. These elementary rational coordinate facts are
also treated in \cite[Appendix A]{GT}. At each time the limiting
measure comes from Haar measure on $H/\Lambda$ by the map
$u\Lambda\mapsto\epsilon(t)u\gamma\Gamma$, with
$\epsilon(t)$ the limiting smooth factor. This follows by
freezing the smooth factor on short time intervals. Central
translations by $H$ commute with it, proving the last claim.
\end{proof}

\subsection{Translations that act on just one prime}

We prove \eqref{eq:weighted} by induction on $\dim G$.
If Lemma~\ref{lem:factor} gives a proper subgroup, use the
progressions and the compact time approximation in its proof.
There are only finitely many new tests for a fixed accuracy,
all on groups of smaller dimension. Thus we may assume
total equidistribution on $G/\Gamma$ in the sense of the
lemma. The abelian case is already proved.

Let the nilpotency class be $s\ge2$ and let $Z_s$ be the
last nontrivial term of the lower central series of $G$.
This is the group series, independently of the filtration
used to express polynomiality. Approximate $F$ by Fej\'er
averaging on the central torus $Z_s/(Z_s\cap\Gamma)$.
The invariant term descends to $G/Z_s$ and is handled by
induction. For a remaining term we have
\begin{equation}\label{eq:vertical}
       F(zx)=\e(\zeta(\log z))F(x)\qquad(z\in Z_s)
\end{equation}
with a nonzero linear functional $\zeta$ integral on
$\log(Z_s\cap\Gamma)$. We will show cancellation for the
product itself in this case.

Write $u_{j,X}\in\R^m$ for the coefficient of degree $j$
of the horizontal polynomial, $1\le j\le d$, where $m$ is
the horizontal dimension. Extract limits in $[0,\infty]$ of
the scaled distances in the following definition for all
rational vectors, positive integers $M$ and $1\le h\le d$.
Define rational vector spaces
\begin{align*}
 R_h&=\left\{a\in(\Q^m)^d:
 X^h\operatorname{dist}\left(\sum_j a_j\cdot u_{j,X},
                      M^{-1}\Z\right)=O(1)
                         \text{ for some } M\ge1\right\},\\
 E_h&=R_h^\perp .
\end{align*}
These are vector spaces by clearing denominators.
The $E_h$ increase with $h$ and
\begin{equation}\label{eq:span}
                 \sum_{h=1}^d\operatorname{pr}_h E_h=\Q^m ,
\end{equation}
where $\operatorname{pr}_h$ takes the $h$-th block.
Otherwise take a nonzero rational form annihilating the sum.
For each $h$ the vector supported at $h$ with this entry
belongs to $R_h$. A common integral multiple of the form
therefore gives a polynomial whose coefficients of all
positive orders $h$ are within $O(X^{-h})$ of integers.
On a further subsequence its exponential converges uniformly
on compact time ranges to a continuous phase of $n/X$.
This contradicts zero mean on every fixed time interval
by total equidistribution.

As for the circle, take $W$ to be the product of the primes of
$\cP$ and set $x=Wn+r$ for a fixed residue $r$. For each
contributing prime write $b_p=(r+v_p)/p$ and $d_p=W/p$.
Consider the joint orbit
\begin{equation}\label{eq:joint}
             \big(g_X(d_p n+b_p)\big)_p
\end{equation}
together with all abelian rotations needed for the reading
rules and residues. The latter are polynomial coordinates
of degree at most one, including any fixed extra residue
data. Apply Lemma~\ref{lem:factor} to this whole orbit. The
arithmetic limit is taken with $P,D,W,r$ fixed. In particular
an interval for $x/(DPX)$ of fixed positive length becomes
an interval for $n/X$ of positive limiting length.
For the fixed primes we can take further subsequences without
changing \eqref{eq:span}, by the initial extraction.
Let $V$ be the projection of the resulting subgroup Lie
algebra onto the horizontal spaces of the copies of $G$,
forgetting the extra rotation coordinates.

For $a\in E_h$ the following vector belongs to $V$,
\begin{equation}\label{eq:vectors}
     \left(d_p^h\sum_{j\ge h}\binom jh b_p^{j-h}a_j\right)_p .
\end{equation}
Indeed take an integral form $(k_p)_p$ annihilating $V$,
extended by zero on the rotations. By part~3 of the lemma,
the coefficient of degree $h$ on \eqref{eq:joint} is within
$O(X^{-h})$ of rationals of bounded denominator. Thus the
vector with $j$-th entry
$\sum_p d_p^h\binom jh b_p^{j-h}k_p$ for $j\ge h$ and zero
otherwise belongs to $R_h$. Pair with $a$ and use rationality
of $V$. This proves \eqref{eq:vectors}.

For each $E_h$ choose a basis over $\Q$ with integral entries.
At all sufficiently large primes the projections in
\eqref{eq:span} still span modulo the prime, by a nonzero
minor. Fix one such prime $p$ in our list. For every vector
\eqref{eq:vectors} from these bases all components other
than the one at $p$ are zero modulo $p$. At $p$ the factor
$d_p$ is a unit. Descending on $h$ shows we can obtain the
projections $\operatorname{pr}_h E_h$ modulo $p$ in this
component by integral combinations of the displayed vectors.
Indeed every higher term with $j>h$ is already available
since $E_h\subset E_j$. Avoid also the finitely many primes
in denominators expressing those inclusions in the chosen
bases. It follows that the horizontal projection contains
integral vectors realizing any requested entry modulo $p$
there and zero modulo $p$ in every other copy. The finite
list of excluded primes was fixed before choosing the band.
In particular we have used integral vectors in $V$, without
clearing a denominator of the subgroup for the joint orbit.
Such a denominator could itself depend on the prime list.

An iterated Lie bracket of length $s$ in $G$ depends only on
the horizontal projections of its inputs. An input in the
derived algebra would make the length at least $s+1$.
Such brackets span the Lie algebra of $Z_s$. By rationality
a fixed integer $C$ puts the brackets on integral horizontal
vectors, after multiplication by $C$, in the logarithmic
lattice of $Z_s$. Choose a bracket on basis vectors with
nonzero integer value $m_0$ under $C\zeta$.
For its $s$ inputs take the vectors just constructed modulo
$p$ and lift them to the joint subgroup Lie algebra.
Their bracket times $C$ belongs to that Lie algebra, is
central in the ambient group and vanishes on the additional
rotations. In every other copy it belongs to $p$ times the
central lattice. At $p$ its value under $\zeta$ is
$m_0\bmod p$ by multilinearity.

Divide the resulting vector by $p$ and exponentiate.
Lemma~\ref{lem:factor} gives a translation preserving the joint
limiting law. It fixes every rotation and every other copy,
since a central lattice element acts trivially on the quotient.
In the $p$-th copy it multiplies the value in
\eqref{eq:vertical} by $\e(m_0/p)\ne1$ for all large $p$.
For example, in the
three-dimensional Heisenberg group with standard horizontal
basis, the central coordinate of the bracket is the
determinant of the two horizontal inputs. Choosing their
matrix equal to the identity modulo $p$ in one copy and
zero in the others gives exactly this translation.

Apply these translations with independent exponents uniform
modulo their respective primes. They commute and preserve
the marginal law of the joint orbit and time. For each
prescribed record the summands in \eqref{eq:select}, now
with the external weight, are independent and centered in
this auxiliary randomness, with bounded moduli as in the
circle case. The maximum over the records is a function
of the orbit data alone. Thus its expectation is unchanged
by the translations and is $o(1)$ by \eqref{eq:hoeff}.
This bound holds before selecting the observed words.
In particular we have used no invariance of the joint law
\emph{with} the arithmetic letters. The cuts in the rotation
coordinates are treated as in Section~\ref{sec:moving}.
At each fixed band the argument applies to every subsequential
limit on it and every residue $r\bmod W$, with a common
concentration bound.

This proves cancellation, also for the fixed periodic models,
and completes the induction for \eqref{eq:weighted}.
Theorem~\ref{thm:gowers} follows.

%% file: ordered.tex
\section{Large prime factors and signs}\label{sec:ordered}

For one Beatty sequence, prime divisors and smooth numbers
have been studied by Banks and Shparlinski \cite{BS}.
One application of the varying functions in
Theorem~\ref{thm:main} concerns a whole list of factors
at each site. For $m>1$ write $\mathcal L(m)$ for the
decreasing list of $\log p/\log m$ over the prime divisors
of $m$, with repetitions and padded with zeros. Put
$\mathcal L(1)=0$. The Poisson--Dirichlet law of parameter
one is the law of the decreasing rearrangement of
\[
        U_1,\ (1-U_1)U_2,\ (1-U_1)(1-U_2)U_3,\ldots
\]
for independent uniform random variables on $[0,1]$.

\begin{cor}\label{cor:lists}
For $n$ uniform up to $X$, with invalid arguments omitted,
suppose that the slopes are linearly independent over $\Q$,
or more generally that the arrays of
Theorem~\ref{thm:moving} satisfy \eqref{eq:hom}. Then
\[
       \big(\mathcal L(B_{j,X}(n)),\lambda(B_{j,X}(n))\big)_{j=1}^k
\]
converges in distribution in $(\ell^1\times\{-1,1\})^k$
to independent Poisson--Dirichlet lists of parameter one and
independent fair signs, all mutually independent.
This holds also with $n$ in any fixed progression.
\end{cor}

\begin{proof}
For a continuous nonnegative function $b$ with compact support
in $(0,\infty)$ and $e=0,1$ take the real multiplicative test
\[
         g_X(m)=\lambda(m)^e\exp\left(
          -\sum_p v_p(m)b(\log p/\log X)\right).
\]
For every fixed modulus $q$ we have uniformly in the classes
\begin{equation}\label{eq:lap}
         P_{X,q}g_X(r)=\ind_{e=0}m_X(g_X)+o(1).
\end{equation}
Indeed at all primes up to $X^\epsilon$ with $\epsilon>0$
sufficiently small, $g_X(p)=(-1)^e$. At the larger primes
randomize to independent signs with the prescribed means
and extend completely multiplicatively. Powers of primes
above $X^\epsilon$ of exponent at least two cost $o(1)$
in each class. For every choice of signs use the proof of
Lemma~\ref{lem:profile}. A surviving character would satisfy
\eqref{eq:distance} on primes up to $X^\epsilon$.
For $e=1$ even the primes $1\bmod q$ preclude this. For
$e=0$ only the principal character can survive, and the
values at the fixed primes dividing $q$ are one.
Formula~\eqref{eq:profile} gives a constant on all classes.
The conclusions are uniform by subsequence selection and
pass to expectations, proving \eqref{eq:lap}.

Use \eqref{eq:subsequence} on any extracted sequence, also
after restriction to the progression as in
Section~\ref{sec:gowers}. Equation~\eqref{eq:lap} reduces all
the joint Laplace tests with sign monomials to the product
law. For a single uniform integer the limiting list is
Billingsley's law \cite{Bill}. In the common normalization
by $\log X$, the coupling of Haddad and Koukoulopoulos
\cite[Theorem 1]{HK} gives expected $\ell^1$ error
$O(1/\log X)$.

For completeness, changing the common denominator to the
individual $\log m$ costs $O(1/\log X)$ in mean $\ell^1$
at each site, by bounded fibres and summation of
$|\log(m/X)|/\log X$. The mass in primes $p\le X^\epsilon$
in the common normalization has expectation
\[
                  \ll \sum_{p\le X^\epsilon}
                      \frac{\log p}{(p-1)\log X}\ll\epsilon
\]
by counting multiples, with a constant depending on the
fixed progression if present. The remaining list has
$O(1/\epsilon)$ entries. This gives tightness, for example
by Markov's inequality at a sequence of decreasing cutoffs
with summable failure probabilities and uniformly vanishing
tails. The Laplace tests are continuous on these nonnegative
lists, since the test functions vanish near zero and the
total masses are bounded. They determine the point measures
away from zero, hence the sorted lists, and sign monomials
determine the finite sign law. This proves the corollary.
\end{proof}

In particular, for the two rows in the opening example,
the largest prime factor of the first exceeds that of the
second with probability tending to $1/2$, also after
prescribing both signs. In fact for $k$ rows every strict
ordering has limiting probability $1/k!$. The largest entry
of a limiting list has no atom, since it is attained by
one of countably many continuous random variables. One can
compare logarithms with the common denominator throughout.
The residue dependence visible to the parity test does not
affect these orderings.

%% file: signs.tex
\section{The shared signs of Liouville and M\"obius}
\label{sec:signs}

Here we drop all independence assumptions on the positive
slopes. Complete multiplicativity gives an exact description
of which bits can be shared by different rows. We use
Theorem~\ref{thm:lambda}, including its low-complexity weights.
Let $\mu$ now denote the M\"obius function.

\subsection{A random word with the limiting law}

Partition the rows by rational ratios of slopes. Number the
groups $g=1,\ldots,k_0$.
In each group write $\alpha_j=a_j\gamma_g$, where the $a_j$
are positive integers with gcd one. Set
\[
            L_g=\operatorname{lcm}_{j\in g}a_j,\qquad d_j=L_g/a_j.
\]
For the rotation data, first draw $\theta$ with Haar law on
the closure of $n\gamma$ modulo one, taking representatives
in $[0,1)$. At a site $(j,h)$ with $j\in g$, $h\in\Z$, set
\[
 C_{j,h}(\theta)=\lfloor a_j(\theta_g+h\gamma_g)+\beta_j\rfloor,
 \qquad J_{j,h}(\theta)=d_j C_{j,h}(\theta).
\]
Take independent fair signs $\epsilon_{g,b}$, $b\in\Z$, across
all groups and indices, independent of the rotation data.

\begin{thm}[Joint words]\label{thm:words}
For $n$ uniform among the positive integers up to $X$, every
fixed finite collection of readings $\lambda(B_j(n+h))$
converges jointly in law to
\begin{equation}\label{eq:word}
                  \lambda(d_j)\epsilon_{g,J_{j,h}(\theta)}.
\end{equation}
A reading of $\mu(B_j(n+h))$ uses the same sign multiplied by
\begin{equation}\label{eq:mask}
     \prod_p \ind_{a_j z_g+C_{j,h}(\theta)\not\equiv0\bmod p^2}.
\end{equation}
Here $z_g$ are profinite integers, drawn jointly with $\theta$
and independently of the signs. For every modulus $q$,
$(\theta,z\bmod q)$ consists of the fractional and integer
parts of a Haar point on the closure of $n\gamma$ in
$(\R/q\Z)^{k_0}$, represented in the half-open cube
of side $q$.
\end{thm}

For example, the readings at $\lfloor\sqrt2\,n\rfloor$ and
$\lfloor2\sqrt2\,n\rfloor$ use $d_1=2,d_2=1$.
For half of the origins the signs are opposite. For the other
half they use different indices and are independent. The mean
of the product is $-1/2$.

\begin{proof}
At an actual origin put $z_g=\lfloor\gamma_g n\rfloor$ and
$\theta_g=\{\gamma_g n\}$. Then
\[
       d_j B_j(n+h)= L_g z_g+J_{j,h}(\theta).
\]
The stated finite-modulus laws follow from rotation, and are
compatible under reduction. Fix a cell on which all the
$C_{j,h}$ in a given finite list and the
$\lfloor L_g\theta_g\rfloor$ are constant. One can further
prescribe $z\bmod q$ for a fixed $q$. These tests give weights
of polynomial word complexity, and have the asserted frequencies
by the same boundary argument as in Lemma~\ref{lem:lifts}.

For the sign moments, factor out the prescribed $\lambda(d_j)$.
Inside this cell the remaining readings are on rows
$\lfloor L_g\gamma_g n\rfloor+b$ with fixed integer shifts $b$.
Cancel even multiplicities within each group. If any factor
remains, choose one as the distinguished site. Its argument
cannot be proportional to another remaining argument in the
same group because the shifts differ. Between groups the slope
ratios are irrational. Apply Theorem~\ref{thm:lambda} with the
cell indicator. If no factor remains, the product is one.
These are exactly the joint sign moments of \eqref{eq:word},
also with the finite residue tests. They determine all the
probabilities by expanding the sign indicators.

For M\"obius the mask for primes $p\le W$ uses a fixed
modulus. Passing from it to all primes costs
$O(\sum_{p>W}1/p^2)$ per reading, by bounded fibres and
the range of the arguments. The same estimate holds in
the model by passing to the limit in each finite tail and
then using monotone convergence. This proves the joint law.
\end{proof}

\begin{cor}[Pairing criterion]\label{cor:pairing}
The limiting mean of a product of Liouville readings is
the product of their $\lambda(d_j)$ times the probability
that every label $(g,J)$ occurs with even multiplicity.
It is nonzero exactly when this pairing is possible at
infinitely many integer origins.
\end{cor}
\begin{proof}
Only the second assertion needs explanation. Each cut in
an irrational rotation coordinate is hit at most once.
Rational coordinates have finite range. A pairing which
recurs at infinitely many origins therefore occurs on a
nonempty relatively open set in the rotation closure,
which has positive Haar measure. The converse follows from
the existence of the frequencies.
\end{proof}

This extends the logarithmic two-site criterion of
\cite[Theorem 1.2(3)]{TW} to ordinary means and to arbitrary
finite collections. The sign multiplying the pairing probability
is fixed across cells. No cancellation between different
successful pairings is possible.

\subsection{A finite test for mixed products}

There is a way to tell whether the infinitely many square
conditions in \eqref{eq:mask} obstruct a pairing. For example,
$\lambda(n)\mu(2n)$ has mean $-4/\pi^2$, since it is minus
the indicator of odd squarefree integers. But
$\lambda(n)\mu(4n)$ vanishes identically. The labels agree
within each pair in both examples.

Take any fixed product $F(n)$ of the readings in
Theorem~\ref{thm:words}, allowing repetitions. At the
arithmetic origin $n$ define $D(n)$ to be the product of
the $\lambda(d_j)$ over the list times two indicators.
The first requires even multiplicities of all labels,
and the second requires all the M\"obius arguments to be
squarefree. Use zero for both sequences at invalid origins.

Put $L=\{v\in\Z^{k_0}:v\cdot\gamma=0\}$. Choose
a positive integer vector $b$ in $L^\perp$, possible
by rational approximation to $\gamma$ within this rational
subspace. Denote the least positive integer in
$\sum_g\Z\gamma_g$ by $A_\gamma$, using one if there is
no such integer. With $r$ the number of M\"obius readings,
let
\[
   S=\{p\text{ prime}: p^2\le r
               \text{ or }p\mid A_\gamma\textstyle\prod_g b_g\prod_j a_j\}.
\]

\begin{prop}\label{prop:finite-mu}
The limiting mean of $F$ is nonzero if and only if the pairing
and avoidance of the squares of the primes in $S$ at the
M\"obius arguments hold at infinitely many origins. Equivalently
these finite conditions have positive mass in the rotation
law at modulus $\prod_{p\in S}p^2$.

For each fixed $s\ge2$ we have
\[
                  \|F-D\|_{U^s([1,X])}\to0 .
\]
In particular the $U^s$ norm of $F$ tends to zero if and only
if its ordinary mean is zero.
\end{prop}

\begin{proof}
Theorem~\ref{thm:words} gives the same limiting mean for
$F$ and $D$, a fixed sign times the probability of the
full set of conditions. Given $\theta$, the residues
$z\bmod m$ have uniform distribution on a coset of the
group of integer translations modulo $m$ annihilated by
\[
       L_m=\{v\in\Z^{k_0}:v\cdot\gamma\in m\Z\}.
\]
Indeed this is the kernel of reduction modulo one on the
rotation closure, as in Section~\ref{sec:residues}.
If $\nu\cdot\gamma=A_\gamma$ for some integral $\nu$, then
$L_m=L+(m/\gcd(m,A_\gamma))\Z\nu$. Otherwise $L_m=L$.
For coprime $m_1,m_2$, reducing $L_{m_1m_2}$ modulo $m_i$
therefore gives the reduction of $L_{m_i}$. The extra
multiplier of $\nu$ is a unit there. By the Chinese remainder
theorem, residues at coprime moduli are conditionally
independent given $\theta$.

For $p\notin S$ translation by $b$ is allowed at modulus $p^2$.
Each $a_j z_g+C_{j,h}$ is then uniform modulo $p^2$, since
$a_j b_g$ is a unit. The probability of passing all $r$
tests at this prime is at least $1-r/p^2$, with no independence
required between the rows. The product of these lower bounds
is positive. It remains a lower bound conditional on $\theta$
and the residues at the primes of $S$. This proves the finite
test. The equivalence with infinitely many origins follows
from the argument about the faces in Corollary~\ref{cor:pairing},
also with the fixed residue tests.

For the norm assertion insert any weight $F_X(g_X(n)\Gamma)$
as in \eqref{eq:nil} in the mean of $F-D$.
Truncate the masks at $p\le W$ at cost $O(\sum_{p>W}1/p^2)$
in the upper limit. On each cell of the proof of
Theorem~\ref{thm:words}, the truncated difference is either
zero or a constant times a product with an unpaired site.
In the latter case the proof of Theorem~\ref{thm:lambda}
works unchanged with the additional weight. Indeed its
words may be supplied at fixed accuracy as in the first
observation of Section~\ref{sec:gowers}, keeping the cell
and residue tests exact. Send the accuracy error to zero
and then $W$ to infinity. This proves uniform cancellation
against the weights. Apply the inverse theorem as in
Section~\ref{sec:gowers}, dividing the difference by two.

If $F$ has mean zero, then $D$ has mean absolute value
tending to zero because of its fixed sign on its support.
Its interval norm tends to zero by bounding all but one
of the factors in the cube average by one. Conversely
the absolute mean is bounded by a constant times the
interval norm by monotonicity on a common cyclic group
of comparable size.
\end{proof}

\subsection{Entropy per step}

Choose a Liouville or M\"obius reading on each row for all times.
Call a label visible at a time if some reading at that time
uses the label with nonzero mask. Choose $D_0$ so large that
equal labels cannot occur at times more than $D_0$ apart.
Such a bound exists because $J_{j,h}=L_g\gamma_g h+O(1)$
uniformly. Let $R$ count the distinct labels visible at time
zero that were not visible at any time $-D_0,\ldots,-1$.

\begin{prop}\label{prop:entropy}
The stationary law in Theorem~\ref{thm:words} has entropy rate
$(\log 2)\E R$ in nats per step. In particular for Liouville
alone and pairwise irrational ratios the rate is
$(\log 2)\sum_j\min(1,\alpha_j)$. If also all $\alpha_j\ge1$,
the vector sequence is normal on the full sign alphabet.
\end{prop}
\begin{proof}
Stationarity follows by translating the arithmetic origin in
the limiting word frequencies. It holds also for visibility
and equality of labels, since changing the time origin adds
a common integer to the labels in each group. The information
giving the equality pattern and visibility in a block of
$H$ times has entropy $o(H)$. For each fixed truncation of
the square masks, polynomially many rotation cells and fixed
residues specify those data. The entropy of the corrections
is bounded above by the sum of binary entropies of the error
probabilities, with arbitrarily small rate by the tail estimate
in Theorem~\ref{thm:words}. Conditional on the data, every
distinct visible label contributes exactly one independent bit.
The expected number of such labels in the block is
$H\E R+O(1)$, since only the first $D_0$ times are affected
by the left endpoint.

With one row per group and no masks, the number of distinct
indices in $H$ times is $H$ for a slope at least one and
$\alpha_jH+O(1)$ for a smaller slope. In the former case
no index repeats, giving the stated normality directly from
\eqref{eq:word}.
\end{proof}

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in exploring
the questions, developing and writing the arguments, checking
sources, carrying out the internal reviews and preparing the
files. The results are proposed proofs. No human verification
is claimed. Formal checks of ordinary Chowla for shifts do
not verify the recovery input in its vector form or the
Beatty arguments here.